\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hcentering,textwidth=156mm,textheight=243mm,
            headheight=14pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{microtype,booktabs,array,tabularx,enumitem}
\usepackage{tikz}
\usetikzlibrary{decorations.markings}
\tikzset{directed/.style={postaction={decorate},decoration={markings,
  mark=at position .52 with {\arrow{latex}}}}}
\usepackage[hidelinks,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\setlist{topsep=4pt,itemsep=3pt,leftmargin=1.8em}
\renewcommand{\arraystretch}{1.17}
\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\epsilon}
\newcommand{\dd}{\mathrm d}

\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}

\newcommand{\one}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\vev}[1]{\langle #1\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\arcosh}{arcosh}

\DeclareMathOperator{\sgn}{sgn}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\DeclareMathOperator{\erf}{erf}

\newcommand{\pres}{\mathcal P_\mathrm{res}}
\newcommand{\pzero}{P_\mathrm{coh}}
\newcommand{\pend}{P_\mathrm{end}}
\newcommand{\pturn}{P_*}
\newcommand{\pfold}{P_f}

\hypersetup{pdftitle={Coherence and collective geometry in a twelve-source transition},pdfauthor={Ce Shen},
  pdfkeywords={Quantum measurement, dephasing, quantum erasure, postselection, hyperbolic geometry, three-dimensional gravity}}

\title[Coherence and collective geometry]{Coherence and collective geometry\\ in a twelve-source transition}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
Two states with identical winding probabilities can have exponentially small overlap. We study a four-holed cut of a twelve-source gravitational amplitude. Gaussian dephasing with \(\gamma_p\to0\) and rate \(\eta_\gamma=\lim(-\log\gamma_p)/p\) changes the decay rate of the transition probability from \(2V_\infty/\pi\) to \(\min\{\eta_\gamma,2V_\infty/\pi\}\), where \(V_\infty\) is a hyperbolic volume. We bound the relative error of a four-term formula across the crossovers. At \(\gamma_p=p^{-3}\) the largest trace distance between pure pointer states is \(O(p^{-1/2})\). The unconditioned state changes by \(O(p^{-1})\) in trace norm, yet the probability rises to order \(p^{-5}\). A fixed trace measurement probes a Gram determinant. We test how the geometry inferred from rare outcomes depends on calibration, erasure and the final projection.
\end{abstract}
\maketitle

\section*{Two states with the same probabilities}

Prepare a state \(\ket{i}\) and test for a state \(\ket{f}\). Suppose a measurement of an intermediate quantum number \(l\) has exactly the same distribution \(\mu_l\) in either state. How small can their overlap be?

Choose the phases of the basis vectors and an overall phase so that
\[
 \ket{i}=\sum_l\sqrt{\mu_l}\ket l,\qquad
 \ket{f}=\sum_l\sqrt{\mu_l}\,e^{-\ii\varphi_l}\ket l .
\]
Try the experiment twice, first without a meter, then with a meter that makes a perfect record of \(l\). In the second experiment ignore the record and perform the same final test. The probabilities of passing are
\[
 \pzero=\left|\sum_l\mu_l e^{\ii\varphi_l}\right|^2,\qquad
 \pres=\sum_l\mu_l^2 .
\]
A perfect record removes every cross term. For example, if two equally likely alternatives have opposite phases, these probabilities are zero and one half. Neither alternative has become more likely. What has changed is whether the two routes to the final state can interfere.

In our example the winding number around a cut on a four-holed surface is \(r=2l+1\). The meter couples to \(l=(r-1)/2\). The number of allowed values of \(l\) grows linearly with an integer \(p\). We find
\[
 \pzero\asymp p^{-1}e^{-2pV(a)/\pi},\qquad
 \pres\asymp \frac{\log p}{p}.
\]
Here \(V(a)\) is the volume of a hyperbolic tetrahedron, with a positive limit \(V_\infty\). Both probabilities go to zero. Their ratio is exponentially large. How much of a record does it take to see the difference?

\clearpage
\section*{How weak a measurement is enough?}

Suppose the pure pointer states for \(l\) and \(m\) have overlap \(e^{-\gamma(l-m)^2}\). Ignoring the pointer has the same effect as applying a random phase \(ls\), where \(s\) is Gaussian with mean zero and variance \(2\gamma\). In either realization the observed probability is
\[
 \cP_p(\gamma)=\mathbb E\,|G_p(s)|^2,\qquad
 G_p(s)=\sum_l\mu_l e^{\ii\varphi_l} e^{\ii(l+1/2)s}.
\]
The half step contributes only a common phase. It is convenient for the winding spectrum. Now compare the value and slope of the amplitude at the origin,
\[
 G_p(0)=A_j,\qquad |A_j|=\sqrt{\pzero},\qquad
 G_p'(0)=\frac{-\ii c_1+o(1)}{2D_j}.
\]
The constant \(c_1>0\) is given in \eqref{eq:constants}, and the quantum dimension \(D_j\) is of order \(p\). The slope is only algebraically small. Squaring the linear approximation and averaging gives, in the very weak regime \(\gamma=o(1/\log p)\),
\[
 \cP_p(\gamma)\sim |A_j|^2+\frac{c_1^2\gamma}{2D_j^2},\qquad
 \gamma_{\rm coh}=\frac{2D_j^2|A_j|^2}{c_1^2}.
\]
At \(\gamma_{\rm coh}\) the probability has doubled to leading order. How much can we actually learn in one trial? Give an observer either of two known pointer states with equal prior probabilities, before the final test. At \(\gamma=p^{-3}\), Corollary~\ref{cor:ptr} and \eqref{eq:example} give
\[
 \max_{l,m}D_{\rm ptr}(l,m)\sim\frac{9\sqrt2}{25\sqrt p},
 \qquad \|\rho_{\rm out}-\rho_{\rm in}\|_1=O(p^{-1}),
 \qquad \cP_p(p^{-3})\asymp p^{-5}.
\]
Here \(D_{\rm ptr}\) is the pointer trace distance. We compare the system before and after the coupling, with no postselection. Even the optimal guessing probability tends to \(1/2\). Yet the transition has lost its exponential suppression.

\begin{figure}[h!]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \draw[thin,->] (0,0)--(6.52,0) node[right] {\(\eta_\gamma\)};
 \draw[thin,->] (0,0)--(0,2.97) node[above] {\(I\)};
 \draw[thin,dashed] (0,2.19) node[left] {\(2V_\infty/\pi\)}--(2.19,2.19)--(2.19,0)
      node[below] {\(2V_\infty/\pi\)};
 \node[below left] at (0,0) {\(0\)};
 \draw[semithick] (0,0)--(2.19,2.19)--(6.12,2.19);
 \node[rotate=45,above] at (1.06,1.06) {\(I=\eta_\gamma\)};
 \node at (9.52,1.36) {\(\displaystyle
  \begin{aligned}
    \eta_\gamma&=\lim_{p\to\infty}\frac{-\log\gamma_p}{p},\\[6pt]
    I&=\lim_{p\to\infty}\frac{-\log\cP_p(\gamma_p)}{p}.
  \end{aligned}\)};
\end{tikzpicture}
\caption{The limiting rate \(I=\min\{\eta_\gamma,2V_\infty/\pi\}\) for \(\gamma_p\to0\). Moving to the right makes the record weaker. At the corner the exponential rate alone cannot resolve the relative weights of the two terms.}
\label{fig:rate}
\end{figure}

At larger strengths even a very unlikely phase slip can account for most successes. Two regions matter, one where real stationary points first appear and one where winding probabilities accumulate. Together with the intercept and slope they give the four terms of Theorem~\ref{th:law}.

What geometry does the test select? A sharp record has marginal law \(\mu_l\), joint probability \(\mu_l^2\) of recording \(l\) and passing, and conditional law \(\mu_l^2/\pres\) among successes. The marginal stays broad while the conditional law concentrates near a degenerate tetrahedron. A second test couples directly to a trace and reads out a Gram determinant (Corollary~\ref{cor:trace}). We compare both tests with parallel transport per unit area, which measures local curvature.

\clearpage
\tableofcontents
\par\vspace{1.5em}
\pdfbookmark[1]{Notation at a glance}{notation}
\begin{center}
\textsc{Notation at a glance}
\end{center}
\smallskip
\begingroup
\small
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
\multicolumn{2}{@{}l}{\emph{The finite system}}\\[2pt]
\(p=25M,\quad j=8M\) & The large parameter and the spin selected in both preparations.\\
\(\ee=2\pi/p,\quad t_n=(n+\tfrac12)\ee\) & The mesh spacing and the angle of channel \(n\), with \(0\le n\le N=p-2-2j\). We write \(t\) for the continuous angle.\\
\(a=t_j,\quad c=-\cos a\) & The external angle at the current \(p\). In an exponential, replacing \(a\) by its limit \(16\pi/25\) can change the prefactor.\\
\(D_n=\sin t_n/\sin(\pi/p)\) & Quantum dimension of channel \(n\).\\
\(k(t),\quad Q_0(t)=\int_0^t k(v)\,\dd v\) & Local quasimomentum and accumulated phase in the convention with negative hopping matrix elements.\\
\midrule
\multicolumn{2}{@{}l}{\emph{The tetrahedron and its double}}\\[2pt]
\(t_c,\quad \cos(t_c/2)\cos(a/2)=c\) & Real turning angle. Here \(k(t_c)=0\). Beyond it the decaying branch has \(k(t)=\ii L(t)\).\\
\(V(a),\quad\Delta=\sqrt{-\det G(a)}\) & Volume at curvature \(-1\) and the positive root from the Gram matrix of outward unit normals. The diagonal entries are \(1\), the others \(-c\).\\
\(t_0=x_0-\ii y_0,\quad y_0>0\) & Complex saddle of the winding sum, with \(\cos t_0=c^2+\ii\Delta\). We reserve \(t_0\) for this point and write the first mesh angle as \(\theta=\ee/2\).\\
\(\Lambda_0=2y_0\) & Length of the marked closed axis in the double.\\
\midrule
\multicolumn{2}{@{}l}{\emph{The meter and the final test}}\\[2pt]
\(\mu_l=U_{lj}^2,\quad H_l=(-1)^l e^{\ii\pi l(l+1)/p}\) & Probability and phase of channel \(l\) in the winding sum.\\
\(\pzero=|U_{jj}|^2,\quad\pres=\sum_l\mu_l^2\) & Success without a record and with a complete record that is subsequently ignored.\\
\(\gamma,\quad u,\quad k_D\) & Strength for the label \(l\), strength for a scale \(f(t_l)\), and pointer momentum. For \(f(t)=t\), \(\gamma=u\ee^2\).\\
\(s_f,\quad s_*\) & First stationary slip and turning frequency in the random phase experiment.\\
\bottomrule
\end{tabularx}
\endgroup
\clearpage

\section{The experiment on a four-holed surface}\label{sec:experiment}

The finite experiment can be specified with two real matrices. Their eigenvectors give the initial and final states. A third basis specifies what the meter records. We first explain how the three bases are related. Sections~\ref{sec:law} and~\ref{sec:proof} give the probability law and its proof. For the interpretation of a successful record one can go directly to Section~\ref{sec:geometry}.

The gravitational realization in \cite{I} uses twelve spinless sources, each of degree \(2j+1\) and dimensionless mass \(2j(1+1/p)\), on the common conic end of a ball. The bare constant is \(\ell/(4G_N)=-(1+1/p)\). One preparation pairs the two ends of each of the six edges of a tetrahedron. The other groups the same incidences into four vertex triples. The ordering, regular-hole cap, normal ordering, compact pairing and common oscillator frequency prescription are those of \cite[Assumption 1.1]{I}. The following finite experiment can equally be taken as its own definition. Our asymptotic statements require this experiment. The realization of a detector in a gravitational integral requires more assumptions, which we identify in Section \ref{sec:collar}.

A record is called unconditional when no final outcome has been required. The disk is the positive four-hole cut on which the two final lines are compared. Its success probability is distinct from the normalized squared signal of all twelve insertions. The parameter \(p\) tends to infinity through multiples of 25. We use the running angles inside exponentials, including when a strength depends on \(p\).

Even the channel distance optimized over inputs and ancillary systems controls only an absolute error here. Proposition \ref{prop:cal} gives three meters with vanishing pairwise diamond distances. At fixed positive meter strength, one gives a polynomial probability, a second multiplies the coherent probability by a finite factor, and a third preserves it to relative error \(o(1)\). We construct the last meter using the complex saddle. This tests the limits of what real calibration data alone can determine.

\subsection{Three ways to cut the surface}
Draw the sphere as a disk with three holes, the rim representing the fourth. Prepare a definite channel of the curve \(Y\), test a channel of \(X\), and put a meter on \(Z\). These three choices fix the experiment.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \foreach \dx in {0,4.94}{
  \begin{scope}[xshift=\dx cm]
   \draw (0,.12) ellipse [x radius=2.06,y radius=1.40];
   \node[inner sep=1pt] at (1.80,-.85) {\(4\)};
   \foreach \x/\lab in {-1.13/1,0/2,1.13/3}{
    \draw (\x,0) circle (.215);
    \node[inner sep=0pt,font=\footnotesize] at (\x,0) {\lab};
   }
  \end{scope}
 }
 \draw (-.565,0) ellipse [x radius=1.12,y radius=.61];
 \draw[dashed] (.565,0) ellipse [x radius=1.12,y radius=.61];
 \node[above,inner sep=2pt] at (-.63,.61) {\(X\)};
 \node[below,inner sep=2pt] at (.63,-.61) {\(Y\)};
 \begin{scope}[xshift=4.94cm]
  \draw (-1.65,0)
   .. controls (-1.65,1.32) and (1.65,1.32) .. (1.65,0)
   .. controls (1.65,-.68) and (.86,-.75) .. (.56,-.15)
   .. controls (.38,.61) and (-.38,.61) .. (-.56,-.15)
   .. controls (-.86,-.75) and (-1.65,-.68) .. cycle;
  \node[below,inner sep=2pt] at (1.12,-.575) {\(Z\)};
 \end{scope}
\end{tikzpicture}
\caption{The final test \(X\) and the preparation \(Y\) surround \(1,2\) and \(2,3\), respectively. A positive exchange of \(1,2\) carries \(Y\) to the measured curve \(Z\) on the right. The route above \(2\) fixes the direction of exchange.}
\label{fig:threecuts}
\end{figure}

To define the matrices for Figure~\ref{fig:threecuts}, set
\begin{equation}\label{eq:fixed}
 \begin{gathered}
 p=25M,\qquad j=8M,\qquad N=p-2-2j,\qquad
 \theta=\pi/p,\quad\ee=2\theta,\quad t_l=(l+1/2)\ee,\\
 a=t_j,\quad c=-\cos a,\quad T=(N+1)\ee=2\pi-2a,\quad
 D_l=\frac{\sin t_l}{\sin\theta},\quad H_l=(-1)^l e^{\ii\theta l(l+1)} .
 \end{gathered}
\end{equation}
We take \(M\) sufficiently large so that \(1/3<c<1/2\). Write \(a_\infty=16\pi/25,\ c_\infty=-\cos a_\infty\), \(L_p=\log(1/\ee)\). In the orthonormal basis \(\ket{x_l}\), \(0\le l\le N\), the two real symmetric matrices are
\begin{equation}\label{eq:jac}
 \begin{gathered}
 X_{ll}=2\cos t_l,\quad Y_{ll}=d_l=\frac{4c^2}{\cos\theta+\cos t_l},
 \qquad B(t)=1-c^2\sec^2(t/2),\\
 Y_{l-1,l}=Y_{l,l-1}=b_l=
 \frac{B(l\ee)\sin(l\ee)}{\sqrt{\sin(l\ee-\theta)\sin(l\ee+\theta)}},
 \quad 1\le l\le N,\qquad b_0=b_{N+1}=0 .
 \end{gathered}
\end{equation}
All unspecified entries vanish. The eigenbasis \(\ket{y_l}\) of \(Y\) with the same respective eigenvalues has change-of-basis matrix \(U=U^{\mathsf T}=U^{-1}\) with positive first row \(U_{0l}=\sqrt{D_l}/D_j\). These facts and the following exchange identity are finite inputs established in \cite[Sections 4 and 7 and Appendix E]{I}.

Take \(B_X=\sum_l H_l P_l^X\), with \(P_l^X=\ket{x_l}\bra{x_l}\) and analogous notation in other bases. In the compact geometry the trace eigenvalues of \(X\) and \(Y\) resolve the winding label. The central spin return of a complete odd-degree conic germ alone would be independent of that label. The exchange in Figure~\ref{fig:threecuts} gives the detector operator \(Z=B_XYB_X^{-1}\). Put \(P_l=P_l^Z,\ \rho=P_j^Y\), and keep \(P_j^X\) as the final test. Then
\begin{equation}\label{eq:identity}
 \begin{aligned}
 \mu_l&=\Tr(P_l\rho)=\Tr(P_l P_j^X)=U_{lj}^2,\qquad \sum_l\mu_l=1,\\
 \bra{x_j}P_l\ket{y_j}&=H_j^{-2}\mu_l H_l,\qquad
 A_j=\sum_l\mu_l H_l=H_j^2 U_{jj}.
 \end{aligned}
\end{equation}
To recover the states in the introduction take \(\ket{i}=\ket{y_j}\) and \(\ket{f}=H_j^{-2}\ket{x_j}\). Choose each eigenvector \(\ket l\) of \(Z\) so that \(\langle l|i\rangle=\sqrt{\mu_l}\). Then \(\langle f|l\rangle=e^{\ii\varphi_l}\sqrt{\mu_l}\) with \(e^{\ii\varphi_l}=H_l\). If \(\mu_l=0\) the choice at \(l\) is immaterial. The rephasing leaves the final projector unchanged.

Reversing the exchange that defines the third curve conjugates the phases with the corresponding reversal of conventions. In particular the sign of a recorded phase slip below is tied to this choice. The total variation of the normalized complex weights \(\mu_l H_l/A_j\) is \(1/|A_j|\). They cannot be used as a positive conditional distribution. For clarity, the finite input can be checked without a choice of phases on individual eigenlines. The diagonal and link equations give
\[
 qXY-q^{-1}YX=-(q^2-q^{-2})Z+
          8c^2(q-q^{-1})\one,\qquad q=e^{\ii\theta}.
\]
Interchange \(X,Y\) by \(U\) to get \(UZU=Z^{\mathsf T}\), so \(Z=B_Y^{-1}XB_Y\). The reversed exchange now gives \(B_X^{-1}\ket{y_l}=\xi_l B_Y\ket{x_l}\). The first row and symmetry of \(B_Y\) give \(\xi_l^{-1}=H_l^{-1}\xi_0^{-1}\), where \(\xi_0^{-1}=D_j^{-1}\sum_k D_k H_k=H_j^4\) by telescoping. Thus \(P_l=B_X P_l^Y B_X^{-1}\) has the matrix element in \eqref{eq:identity}.

\subsection{The undephased scale and the sample space}
Let \(G(a)\) have diagonal one and off-diagonal entries \(-c\), put \(\Delta=\sqrt{-\det G(a)}\), and let \(V(a)\) be the volume of the tetrahedron of sectional curvature \(-1\) and interior dihedral angle \(\pi-a\). The no-meter probability supplied by the oriented contour of \cite[Sections 5--7]{I} is
\begin{equation}\label{eq:coh}
 \pzero=|A_j|^2=\frac{\sin^2 a}{p\Delta}
                  e^{-2pV(a)/\pi}\,[1+O(p^{-1})].
\end{equation}
For a sharp meter record \(l\), the joint event of that record and success has probability \(\mu_l^2\) by \eqref{eq:identity}. This is also the expectation of \(P_lP_j^X P_l\) in \(\rho\). The sample spaces are
\begin{center}\small
\begin{tabularx}{.98\linewidth}{@{}YlY@{}}
\toprule
Experiment & Probability & Conditioning\\
\midrule
Read \(l\) on \(Z\) & \(\mu_l\) & None\\
Pass with no meter & \(\pzero\) & None\\
Read \(l\) and pass & \(\mu_l^2\) & Joint event\\
Pass with a sharp record & \(\pres=\sum_l\mu_l^2\) & Record not selected\\
Find \(l\) among these successes & \(\mu_l^2/\pres\) & Final test passed\\
\bottomrule
\end{tabularx}
\end{center}
To convert the disk result to a twelve-source squared signal we require the meter to implement the stated operation on the four-hole factor and to leave the vacuum closures unchanged. With these hypotheses the leading contraction in \cite[Appendix D]{I} supplies the common factor \(D_j^{-8}\). At the displacement \(\delta=e^{-p^3}\) of \cite[Section 4]{I} the incoming normalized period vectors have errors bounded by \(p^{C p^2}\delta^2\) times a constant. A contraction, including a unitary dilation followed by a projection, cannot increase the norm of this error. Squaring the output norm costs at most a factor of two in absolute error. Any isometric extension agreeing on this leading subspace has the same error bound, since the remaining components have small norm before the operation. It is negligible relative to all total probabilities estimated below. This conversion uses the original reference norms, with no readjustment after the measurement. Interpreting the factor as an acceptance probability requires a physical implementation of the closures. We count trials on the disk below.

\subsection{Which windings are present before the measurement?}
The weak limit of \(\sum_l\mu_l\delta_{t_l}\) is the image \(\nu\) of uniform \(\varphi\in[0,2\pi]\) under
\begin{equation}\label{eq:weak}
 \cos t=1-b-b\cos\varphi,\qquad
 b=1-\frac{2c_\infty^2}{1-c_\infty}.
\end{equation}
Indeed \(\sum_l\mu_l(2\cos t_l)^k=(Y^k)_{jj}\). For fixed \(k\) every path of \(k\) links stays within \(k\) rows of \(j\), where the diagonal and link tend to \(2(1-b),b\). The constant chain has the asserted Fourier law after a shift of \(\varphi\) by \(\pi\). Polynomial approximation on the real spectrum proves the result. The limiting law has no atoms. Its support reaches the turning angle studied below, yet no positive fraction is at the turning angle itself.

\section{Four contributions to the transition probability}\label{sec:law}
\subsection{A positive heat average}
In the language of environment-induced decoherence \cite{Sch}, we retain the reduced state after a coupling diagonal in the order basis. Different readouts of the same environment will matter in Section \ref{sec:erase}. Let \(\widehat l=\sum_l lP_l\). The unselective channel and its fixed final probability are
\begin{align}
 \mathcal{D}_\gamma(\sigma)&=\sum_{l,m}e^{-\gamma(l-m)^2}P_l\sigma P_m,
                         \qquad \gamma\ge0,\label{eq:channel}\\
 \cP_p(\gamma)&=\Tr\!\left[P_j^X\mathcal{D}_\gamma(\rho)\right]
       =\sum_{l,m}\mu_l\mu_m H_l\bar H_m e^{-\gamma(l-m)^2}.\label{eq:prob}
\end{align}
It is a mixture of rotations generated by \(\widehat l\) with Gaussian variance \(2\gamma\), hence completely positive and trace preserving. Define
\begin{equation}\label{eq:heat}
 \begin{gathered}
 G_p(s)=\sum_{l=0}^N\mu_l H_l e^{\ii(l+1/2)s},\qquad
 k_\gamma(s)=\sum_{h\in\mathbb Z}
         \frac{\exp[-(s-2\pi h)^2/(4\gamma)]}{\sqrt{4\pi\gamma}},\\
 \cP_p(\gamma)=\int_{-\pi}^\pi k_\gamma(s)|G_p(s)|^2\,\dd s
                       \quad(\gamma>0).
 \end{gathered}
\end{equation}
The half step makes \(G_p\) antiperiodic. It cancels in the probability. The representation with real random slips has a positive joint law for the slip and acceptance. A physical pointer can give the same unselective channel with different conditional records.

Why are particular values of the slip so effective? On the oscillatory part of the spectrum one term of the amplitude has phase \((\phi(t)+st)/\ee\). Two nearby orders then add in phase when \(s=-\phi'(t)\) to leading order, modulo \(2\pi\). With \(k(t)\) the quasimomentum of the negative-link recurrence in Appendix~\ref{app:turn}, put
\begin{equation}\label{eq:angles}
 \begin{gathered}
 \cos(t_c/2)\cos(a/2)=c,\quad 0<t_c<a<T,\\
 k(t)=\arccos\left(\frac{1+c}{B(t)}-1\right),\qquad Q_0(t)=\int_0^t k(z)\,\dd z,\\
 \phi(t)=t^2/2-\pi t+2Q_0(t),\qquad
 \sigma(t)=-\phi'(t)=\pi-t-2k(t),\qquad 0\le t\le t_c .
 \end{gathered}
\end{equation}
The two distinguished positive slips are
\[
 s_f=\min_{[0,t_c]}\sigma(t)=\sigma(t_f),\qquad
 b_f=-k''(t_f)>0,\qquad s_*=\pi-t_c .
\]
Indeed
\[
 \tan^2(k/2)=1-2c-\frac{2c^2}{1+c}\tan^2(t/2).
\]
Thus \(-2k'\) increases strictly from zero to infinity with positive derivative inside. The unique minimum is interior and nondegenerate. An allowed zero of \(\sigma\) would require
\(w^2-(1+c)w+c+c^2=0\) with \(w=\sin(t/2)\). Its discriminant is \((1-3c)(1+c)<0\), whereas \(\sigma(t_c)>0\). Consequently \(0<s_f<s_*<\pi\). The first slip produces a stationary phase in the interior of an allowed interval. The second is the limiting consecutive phase difference, with sign reversed, at the end of that interval.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \draw[->] (-.16,0)--(7.44,0) node[right] {\(t\)};
 \draw[->] (0,-.14)--(0,3.51) node[above] {\(s\)};
 \draw[thin,densely dotted] (2.9,0)--(2.9,1.06) (6.68,0)--(6.68,3.05)
                            (0,3.05)--(6.68,3.05);
 \draw[thin,dashed] (0,.50)--(6.68,.50)
                     (0,1.06)--(6.68,1.06)
                     (0,1.56)--(6.68,1.56);
 \node[left] at (0,3.05) {\(s_*\)};
 \node[left] at (0,2.15) {\(\sigma(0)\)};
 \node[left] at (0,1.06) {\(s_f\)};
 \node[below] at (2.9,0) {\(t_f\)};
 \node[below] at (6.68,0) {\(t_c\)};
 \draw[semithick] (0,2.15) .. controls (1.06,1.37) and (1.94,1.06) .. (2.9,1.06)
                           .. controls (4.69,1.06) and (6.68,1.48) .. (6.68,3.05);
 \fill (2.9,1.06) circle (1.45pt) (6.68,3.05) circle (1.45pt);
 \node at (4.35,2.12) {\(s=\sigma(t)\)};
 \node[anchor=west] at (6.90,1.56) {two roots};
 \node[anchor=west] at (6.90,1.06) {double root};
 \node[anchor=west] at (6.90,.50) {no roots};
\end{tikzpicture}
\caption{Roots of \(\sigma(t)=s\) for the phase branch \(\phi(t)+st\). The three dashed levels show how two stationary points meet at \(s_f\). The endpoint contributes at the distinct slip \(s_*\). The drawing is schematic.}
\label{fig:slips}
\end{figure}

The ordering of the levels in Figure~\ref{fig:slips} follows directly from the half-angle formula. Indeed \(k(0)<\pi/2\) and
\[
 \tan(t_c/2)=\sqrt{(1+c)/2}\,\tan k(0)<\tan k(0).
\]
Hence \(s_f<\sigma(0)<s_*\). The equation \(\sigma(t)=s\) has no real solution below \(s_f\), one double solution at \(s_f\), and two simple solutions for \(s_f<s<\sigma(0)\). Appendix~\ref{app:band} checks the other phase branches and their aliases. The coalescing pair gives the first stationary contribution. The accumulation at \(t_c\) requires a different estimate.

Use the constants
\begin{equation}\label{eq:constants}
 \begin{gathered}
 v=\frac{c_\infty}{1-c_\infty},\qquad u(\psi)=v^2+(1-v^2)\cos\psi,\qquad
 c_1=\sqrt2\int_0^{2\pi}\frac{\dd\psi}{2\pi[1+u(\psi)]^{3/2}},\\
 A_f=s_f^2/4,\quad A_*=s_*^2/4,\qquad
 K_f=\frac{\sin^2 a}{2\pi B(t_f)^2\sin^2k(t_f)\sqrt{2s_f b_f}},
 \qquad K_*=\frac{\cot(t_c/2)}{\pi^{3/2}} .
 \end{gathered}
\end{equation}
Of the coefficients below, only \(c_1\) is evaluated at the limiting angle. It is strictly positive.

It is useful to match each term to a part of the experiment. The central Gaussian samples both the coherent amplitude and its slope. At \(s_f\), two real stationary points meet and the heat kernel first samples a stationary contribution. At \(s_*\), the phase increments of many orders near the turning point nearly agree. Their total weight in the squared amplitude contains the logarithm \(L_p\). The last two mechanisms sample different parts of the same tail of the Gaussian.

\begin{theorem}[Continuous loss of coherence]\label{th:law}
For every sequence \(\gamma=\gamma_p>0\) tending to zero,
\begin{equation}\label{eq:four}
 \boxed{\begin{gathered}
 \cP_p(\gamma)=(1+o(1))\big[\pzero+\pend+\pfold+\pturn\big],\\
 \pzero=|A_j|^2,\qquad \pend=\frac{c_1^2\gamma}{2D_j^2},\qquad
 \pfold=K_f\ee\,e^{-A_f/\gamma},\qquad
 \pturn=K_*\ee L_p\,\gamma^{-1/2}e^{-A_*/\gamma}.
 \end{gathered}}
\end{equation}
The relative error refers to the positive sum. For \(\gamma\) bounded below by any fixed positive value, uniformly including \(\gamma\to\infty\), the answer is
\begin{equation}\label{eq:fixedheat}
 \cP_p(\gamma)=(1+o(1))\,2\pi k_\gamma(s_*)\,
                        \frac{\ee L_p}{\pi^2}\cot(t_c/2).
\end{equation}
At full resolution one has the sharper additive estimate
\begin{equation}\label{eq:sharp}
 \pres=\frac{\ee L_p}{\pi^2}\cot(t_c/2)+O(\ee).
\end{equation}
For the small-strength estimate let \(\mathcal S_p(\gamma)=\pzero+\pend+\pfold+\pturn\), where the terms are as in \eqref{eq:four}. There are constants \(C,\gamma_1>0\) independent of \(p\) such that for large \(p\),
\[
 \left|\cP_p(\gamma)-\mathcal S_p(\gamma)\right|
       \le C(\sqrt{\gamma}+L_p^{-1}) \mathcal S_p(\gamma)
                  \qquad(0<\gamma\le\gamma_1).
\]
\end{theorem}
In particular \eqref{eq:four} does not give a separate relative approximation for a term exponentially below the others. The common bound gives a vanishing relative error along every sequence of positive strengths tending to zero. For fixed strengths use \eqref{eq:fixedheat}.

\subsection{Three comparisons of scale}
Each crossover in Figure~\ref{fig:scales} occurs where two neighboring terms in \eqref{eq:four} are equal.
\begin{enumerate}[label=(\roman*)]
\item The first relative response occurs at
\begin{equation}\label{eq:gcoh}
 \gamma_\mathrm{coh}=\frac{2D_j^2|A_j|^2}{c_1^2}
 \sim\frac{2p\sin^4 a}{\pi^2\Delta c_1^2}\,e^{-2pV(a)/\pi}.
\end{equation}
If \(\gamma/\gamma_\mathrm{coh}\to z<\infty\), then
\(\cP_p(\gamma)/\pzero\to1+z\). The scale is exponential.
\item Write \(K_e=c_1^2/(8\sin^2 a)\), so \(\pend\sim K_e\ee^2\gamma\).
The first real stationary phase overtakes the low orders when
\[
 \frac{A_f}{\gamma}=L_p+\log(1/\gamma)+\log(K_f/K_e)+o(1).
\]
This strength is of order \(1/\log p\).
\item The turning point overtakes the first real stationary phase when
\[
 \frac{A_*-A_f}{\gamma}=\log L_p+\tfrac12\log(1/\gamma)+
                                      \log(K_*/K_f)+o(1).
\]
Its order \(1/\log\log p\) depends on the accumulation of logarithmic layers. A single transition-width estimate misses that factor.
\end{enumerate}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \draw[->] (0,0)--(11.6,0) node[right] {\(\gamma\)};
 \foreach \x/\lab in {2.75/{\gamma_{\mathrm{coh}}},5.6/{1/\log p},8.55/{1/\log\log p}}
   \draw (\x,.12)--(\x,-.12) node[below] {\(\lab\)};
 \foreach \x/\term in {1.37/\pzero,4.17/\pend,7.08/\pfold,10.03/\pturn}
   \node[above=2pt] at (\x,0) {\(\term\)};
\end{tikzpicture}
\caption{The dominant term as \(\gamma\) increases within \(\gamma_p\to0\). Adjacent terms compete near each tick. Only the orders of the crossover scales are shown.}
\label{fig:scales}
\end{figure}

Put \(V_\infty=V(a_\infty)\). For \(\gamma_p\to0\) with \(-p^{-1}\log\gamma_p\to\eta_\gamma\in[0,\infty]\), Theorem \ref{th:law} gives
\begin{equation}\label{eq:rate}
 -\frac1p\log\cP_p(\gamma_p)\ \longrightarrow\
                     \min\{\eta_\gamma,2V_\infty/\pi\}.
\end{equation}
As Figure~\ref{fig:rate} illustrates, the rate saturates. For \(\eta_\gamma>0\) the two heat tails are smaller than either finite exponential rate. At \(\eta_\gamma=0\) the low-order term alone suffices for a lower bound on the probability. The full squared signal has the same rate. Thus the iterated limits of the logarithmic rate are zero for \(p\to\infty\) first at fixed positive strength, and \(2V_\infty/\pi\) in the reverse order. Both iterated limits of the ordinary probability are zero.

\section{Proof of the four-term law}\label{sec:proof}
We separate a small interval of phase slips, the first stationary band and a neighborhood of the angle \(s_*\). The input estimates are stated here and proved in the appendices. The comparison of errors between bands is part of the proof.

\subsection{Three uniform estimates}
\begin{lemma}[Concentration at the turning angle]\label{lem:turn}
The resolved probability satisfies \eqref{eq:sharp}. Extend the sequence \(\mu_l H_l\) by zero off its support. Then
\begin{equation}\label{eq:chord}
 \frac1{2\pi}\int_{-\pi}^\pi |e^{\ii(s-s_*)}-1|^2 |G_p(s)|^2\dd s
   =\sum_l|\mu_{l+1}H_{l+1}-e^{-\ii s_*}\mu_lH_l|^2=O(\ee).
\end{equation}
In the sharp record conditioned on success, \(d=t_c-t_l>0\) with probability tending to one. On that event
\begin{equation}\label{eq:layers}
 \frac{-\log d}{L_p}\ \Longrightarrow\ \mathrm{Uniform}[0,2/3].
\end{equation}
\end{lemma}
The proof in Appendix \ref{app:turn} controls the absolute error in a real two-wave expansion, without dividing by its oscillating cosine. Only \(O(1/L_p)\) of the successful sharp records are within a fixed number of transition widths of \(t_c\).

\begin{lemma}[The low orders]\label{lem:low}
On every compact subinterval of the limiting interval \((-s_f,s_f)\), for each fixed integer \(k\ge0\), one has the following convergence with \(k\) real derivatives,
\begin{equation}\label{eq:low}
 D_jG_p(s)\longrightarrow -\frac{\ii\sin s}{\sqrt2}
             \int_0^{2\pi}\frac{\dd\psi}{2\pi[\cos s+u(\psi)]^{3/2}} .
\end{equation}
In particular \(G_p(0)=A_j,\ D_j G_p'(0)=-\ii c_1/2+o(1)\).
\end{lemma}
Appendix \ref{app:low} derives this from a positive-frequency projection and a Legendre limit at the first few rows. The even part of the spectrum alone is exponentially small on this interval. Dropping the odd part would lose the term \(\pend\).

\begin{lemma}[First stationary phase in mean square]\label{lem:first}
Choose \(\delta_s>0\) fixed so that
\(2\delta_s<\min\{s_f,s_*-s_f,\pi-2k(0)-s_f\}\)
for all large \(p\). This keeps the bands \(|s\mp s_f|<\delta_s\) away from zero, the turning frequency and the nearest competing alias. Let \(\chi_f(t)\) be a fixed smooth cutoff in \((0,t_c)\), equal to one on a neighborhood of all solutions of \(\sigma(t)=s\) in the closed positive band for all large \(p\). Choose the neighborhood with fixed margin, using the limiting minimum. Write
\[
 a_f(t)=\frac{\sin a\,\chi_f(t)}{2\pi B(t)\sin k(t)},\qquad
 G_\mathrm{loc}(s)=e^{-\ii\ee/8}\sum_l\ee a_f(t_l)
                           e^{\ii[\phi(t_l)+s t_l]/\ee}.
\]
Then
\begin{equation}\label{eq:band}
 \int_{|s-s_f|<\delta_s}|G_p-G_\mathrm{loc}|^2\dd s+
 \int_{|s+s_f|<\delta_s}|G_p|^2\dd s=O(\ee^{4/3}).
\end{equation}
\end{lemma}
The sign of the first band here is fixed by \(H_l\). Appendix \ref{app:band} proves the estimate, including the termination of the real wave. The smaller of the two real thresholds is separated from all others for the present fixed limiting angle.

\subsection{Central contribution down to exponentially weak records}
Fix a small interval \(|s|<r_0\) about zero. By Lemma \ref{lem:low},
\[
 D_jG_p(s)=D_j A_j+\tfrac12(-\ii c_1+o(1))s+O(s^2)
\]
there. The second derivative is bounded uniformly and the error in the scaled linear coefficient is \(O(p^{-1/2})\) by Appendix \ref{app:low}. The odd linear cross term integrates to zero against the centered heat kernel. The squared slope times \(2\gamma\) gives \(c_1^2\gamma/2\) in these scaled units. The other cross terms and remainder integrals are bounded by
\(C(D_j|A_j|\gamma+\gamma^{3/2}+\gamma^2)\).
Since \(D_j|A_j|\to0\), this is \(o(\gamma)\). The omitted Gaussian tails of these terms, and the other images of the central Gaussian on the interval, give \(o(D_j^2\pzero+\gamma)\). Consequently the central contribution is \(\pzero+\pend+o(\pzero+\pend)\), uniformly along every vanishing sequence. Quantitatively, writing \(a_p=D_j|A_j|\), the worst constant--remainder cross term satisfies \(a_p\gamma/(a_p^2+\gamma)\le\sqrt\gamma/2\). The integrated central error is therefore bounded by \(C(p^{-1/2}+\sqrt\gamma)(\pzero+\pend)\), even when the slope and constant contribute equally.

Choose a fixed \(\eta_0>0\) so small that \(r_0^2/(4\eta_0)>3\) and \(A_f/\eta_0>3\) for all large \(p\). If \(\gamma\le\eta_0/L_p\), the estimate \(|G_p|\le1\) outside that interval already gives \(o(\ee^2\gamma)\). Indeed \(e^{-b/\gamma}/\gamma^m\) for fixed \(b>0,m\) is increasing for small enough \(\gamma\), and at the upper endpoint any powers of \(L_p\) are absorbed by the strict excess in the exponential. More precisely \(e^{-r_0^2/(4\gamma)}/(\ee^2\gamma)\le C L_p\ee^{r_0^2/(4\eta_0)-2}\). The ratio \((\pfold+\pturn)/\pend\) is bounded by \(C L_p^{5/2}\ee^{A_f/\eta_0-1}\). Both are \(O(L_p^{-1})\). For the remaining estimates take \(\eta_0/L_p\le\gamma\le\gamma_1\), with \(\gamma_1>0\) a sufficiently small fixed constant. All constants below are uniform in this range. Off the central interval but inside any fixed smaller subinterval of \((-s_f,s_f)\), the uniform \(O(\ee)\) bound of Lemma \ref{lem:low} bounds the contribution by \(C\gamma^{-3/2}e^{-r_0^2/(4\gamma)}\pend\).

\subsection{The first band}
Multiply \(k_\gamma\) by a nonnegative smooth cutoff about \(s_f\) with support of half-width \(\delta_s\), equal to one on the band of half that width. Write \(w\) for this product and \(A_-=(s_f-\delta_s)^2/4\). Each fixed derivative of \(w\) is bounded by \(C_n\gamma^{-C_n}e^{-A_-/\gamma}\). Integer differences of the two frequency indices give
\begin{equation}\label{eq:local}
 \int w(s)|G_\mathrm{loc}(s)|^2\dd s=
  2\pi\ee\int |a_f(t)|^2 w(-\phi'(t))\dd t+
              O(\ee^2\gamma^{-C} e^{-A_-/\gamma}).
\end{equation}
For a difference \(n\), the amplitudes can be replaced by \(|a_f|^2\) and the phase difference divided by \(\ee\) by \(n\phi'\) at cost \(C\ee(|n|+n^2)\) in the product. Extend the smooth coefficients beyond their compact support before estimating. There are \(O(\ee^{-1})\) base indices for each \(n\), each with prefactor \(\ee^2\). This yields the power \(\ee^2\) in the error after summing the replacements. Fourier coefficients of \(w\) with those weights are absolutely summable with the indicated derivative bound. Fourier inversion then evaluates \(w\) at \(-\phi'\). A first-derivative bound controls replacement of the remaining sum by its integral. This proves \eqref{eq:local} for a fixed band, even when two stationary contributions oscillate against each other. In the convention \(\widehat w_n=(2\pi)^{-1}\int w(s)e^{-\ii ns}\dd s\), the difference \(l-l'=n\) gives \(2\pi\widehat w_{-n}\). Four integrations by parts suffice for \(\sum_n(1+n^2)|\widehat w_n|\). The half-step offsets cancel exactly. No pointwise averaging of the interference of the two stationary points is used.

Now \(\sigma(t)=s_f+b_f(t-t_f)^2+O((t-t_f)^3)\). In the central part of the band the heat exponent has quadratic part \(-s_f b_f(t-t_f)^2/(2\gamma)\). The real Gaussian estimate, quantified below, gives
\[
 2\pi\ee |a_f(t_f)|^2\frac{e^{-A_f/\gamma}}{\sqrt{2s_f b_f}}\,[1+O(\sqrt\gamma)]
                           =\pfold[1+O(\sqrt\gamma)] .
\]
Shrink \(\delta_s\) so that \(A_f-A_-<\eta_0/6\) uniformly. The exponential penalty for the larger weight at the inner edge is then at most \(\ee^{-1/6}\). Even after this penalty \eqref{eq:band} times the maximum weight is \(o(\pfold)\), since \(\gamma^{-1}=O(L_p)\). The mixed term is negligible by Cauchy--Schwarz. The same argument handles the error in \eqref{eq:local} and the negative band. Transition regions of the cutoff to the left are inside the preceding compact estimate.

Here are explicit relative costs. Divide the weighted squared error in \eqref{eq:band} by \(\pfold\). Up to a uniform constant the quotient is bounded by
\[
 \ee^{1/3}\gamma^{-1/2} e^{(A_f-A_-)/\gamma}
         \le C\ee^{1/6}L_p^{1/2}.
\]
The mixed term costs its square root, \(O(\ee^{1/12}L_p^{1/4})\). The Fourier replacement costs \(O(\ee^{5/6}L_p^C)\). Both are \(O(1/L_p)\). In the real integral use the smooth coordinate
\(v=\sgn(t-t_f)\sqrt{(\sigma(t)^2-s_f^2)/4}\)
near the minimum. Its derivative there is \(\sqrt{s_f b_f/2}\), bounded away from zero. The transformed density differs from its central value by \(O(|v|)\), giving relative error \(O(\sqrt\gamma)\). The remaining support and the noncentral heat images have a fixed excess in the exponent. All constants are uniform since the angle stays near its strict limiting value.

\subsection{The logarithmic layers and the rest of the circle}
Off an arc of radius \(\gamma^2\) about \(s_*\) modulo \(2\pi\), the unweighted integral of \(|G_p|^2\) is \(O(\ee/\gamma^4)\) by \eqref{eq:chord}. Thus where \(|s|\ge s_f+\delta_s/2\) and outside that arc, the remaining contribution is bounded by
\[
 C\ee\gamma^{-9/2}\exp[-(s_f+\delta_s/2)^2/(4\gamma)]=O(\sqrt\gamma\,\pfold).
\]
On the arc the heat weight is
\((4\pi\gamma)^{-1/2}e^{-A_*/\gamma}[1+O(\gamma)]\).
By Parseval the unweighted mass there differs from \(2\pi\pres\) by at most \(O(\ee/\gamma^4)\). After multiplication by the arc weight the error is \(O(\sqrt\gamma\,\pfold)\), even when the unweighted bound exceeds the total mass. To keep both exponential gaps explicit, choose any fixed \(\kappa>0\) smaller than both limiting gaps
\[
 (s_f+\delta_s/2)^2/4-A_f,\qquad A_*-A_f .
\]
For the weighted integral \(I_*\) on the small arc, \eqref{eq:sharp} and the preceding estimates give
\[
 |I_*-\pturn|
   \le C(\gamma+L_p^{-1})\pturn+
               C\gamma^{-9/2}e^{-\kappa/\gamma}\pfold .
\]
The last coefficient is \(O(\sqrt\gamma)\). The off-arc remainder beyond both bands has the same bound in units of \(\pfold\). Use the band cutoffs and their nonnegative complement, splitting that complement at the two band edges \(|s|=s_f\pm\delta_s/2\). Its inner piece lies in a fixed compact arc of Lemma \ref{lem:low}, and its outer piece is covered by the chord estimate. Thus no part of the heat integral is counted twice. Adding the central, band and arc bounds proves \eqref{eq:four} and the stated common relative estimate.

For \(\gamma\ge\gamma_0>0\) the periodic densities are uniformly Lipschitz and bounded below by a positive constant. Use their Fourier series for the derivative bound and convergence to the uniform density, and positivity on bounded strength intervals for the lower bound. The chord moment relative to \(2\pi\pres\) is \(O(1/L_p)\). Thus the density in the integral can be replaced by \(k_\gamma(s_*)\) up to relative \(o(1)\), proving \eqref{eq:fixedheat}. The full resolution claim is established in Appendix \ref{app:turn}.\hfill\(\square\)

\section{Which geometry does a successful record select?}\label{sec:geometry}
\subsection{A sharp intermediate outcome}
The two amplitudes entering the joint event each contain the overlap of an angle \(a\) with an intermediate angle \(t_l\). Replace one opposite off-diagonal pair of \(G(a)\) by \(\cos t\). In the two antisymmetric directions the eigenvalues are \(1-\cos t,1+c\). On the symmetric directions the block is
\[
 \begin{pmatrix}1+\cos t&-2c\\-2c&1-c\end{pmatrix}.
\]
Thus the determinant is
\begin{equation}\label{eq:gram}
 (1-\cos t)(1+c)\big[(1+\cos t)(1-c)-4c^2\big].
\end{equation}
It vanishes at \(t_c\), is positive in the neighboring allowed region and negative at the coherent target \(t=a\). Equation \eqref{eq:layers} implies \(t_l\to t_c\) in conditional probability from the allowed side. In particular the determinant of each auxiliary overlap tends to zero. The size of a fixed-curvature tetrahedron in this family also tends to zero at the coalescing branch. To see it, the three-face principal minors stay positive at \(t_c\). The Gram matrix there has a simple null vector with all entries of one sign, by the displayed block. Its adjugate has rank one. Consequently the pair products of the normalized dual vertices approach the common coincidence value. In the spherical continuation all short distances tend to zero, and on the hyperbolic side all distances do the same. A convex cell inside their shrinking normal ball has vanishing volume.

Three distinctions follow. The target with all six angles \(a\) has not changed. The unconditioned \(\mu_l\) still has the broad limit \eqref{eq:weak}. The conditional concentration is on two intermediate overlaps at the measured shared angle. Replacing the coherent tetrahedron by a flat one in a putative microscopic solution would assume precisely the identification that this experiment cannot establish.

\subsection{A recorded random slip}
For the realization of \eqref{eq:heat} by a classical random pulse, a statistic \(f\) of the accepted slips has expectation
\begin{equation}\label{eq:post}
 {\mathbb E}(f\mid\mathrm{pass})=
 \frac{\int_{-\pi}^\pi f(s)k_\gamma(s)|G_p(s)|^2\dd s}{\cP_p(\gamma)} .
\end{equation}
When one of the last three terms of \eqref{eq:four} accounts for a fraction tending to one of the sum, the proof gives the conditional laws below. The assertions concern the pulse implementation alone.
\begin{itemize}
 \item If \(\pend\) dominates, \(s/\sqrt{2\gamma}\) has limiting density
 \(x^2e^{-x^2/2}/\sqrt{2\pi}\). Indeed the linear term of \eqref{eq:low} is squared before the Gaussian is applied.
 \item If \(\pfold\) dominates, \((s-s_f)/\gamma\) tends to the gamma distribution of shape \(1/2\) and rate \((\lim s_f)/2\). Insert a smooth compact test of this variable in \eqref{eq:local}. Its derivative costs are powers of \(1/\gamma\). The leading variable is \(b_f(t-t_f)^2/\gamma\) in a real Gaussian of variance \(\gamma/(s_f b_f)\). The resulting limiting density has mass one, giving tightness.
 \item If \(\pturn\) dominates, the conditional mass within \(\gamma^2\) of \(s_*\) tends to one, by the last estimate in Section \ref{sec:proof}.
\end{itemize}
For a uniform pulse, the conditional chord variance about \(s_*\) is \(O(1/L_p)\) by \eqref{eq:chord}. The marginal slip prior remains uniform. The two records, winding and random slip, give different conditional information even when they induce exactly the same unselective channel.

\subsection{What an ordered insertion measures}
The undephased winding weights also admit the oriented contour of \cite[Section 7]{I}. Its saddle \(t_0=x_0-\ii y_0\) is
\begin{equation}\label{eq:saddle}
 t_0=2\arcsin\!\left(\frac{1+c-\ii\sqrt{(3c-1)(1+c)}}2\right),
 \qquad \cos t_0=c^2+\ii\Delta,\quad \phi'(t_0)=0 .
\end{equation}
Here \(k\) in \eqref{eq:angles} is continued below the real turn. The marked longitude of the associated double has length \(\Lambda_0=2y_0\) and angle \(2x_0-2\pi\). An even insertion \(f\) holomorphic throughout the deformation and uniformly bounded on the arcs and a fixed complex neighborhood of the saddle gives a normalized complex amplitude \(f(t_0)+O(\ee)\) by the saddle estimate. Odd or nonsmooth continuations through the lower endpoint require a separate test. In particular a direct linear pulse has derivative \eqref{eq:low}. The weak real law, the conditional order distribution, and this complex saddle evaluation are three inequivalent observables. Section \ref{sec:calib} makes the dependence on the measuring function quantitative.

\section{How much does the input state change?}\label{sec:back}
The distributions in Section~\ref{sec:geometry} describe the trials that passed. We now keep every trial and compare the density matrices immediately before the final projection. This comparison also detects a change in observables that do not commute with the meter.
\subsection{The scale of a change in the state}
On the same positive disk, the survival probability of the input is
\[
 F_p(\gamma)=\Tr[\rho\,\mathcal{D}_\gamma(\rho)]
             =\sum_{l,m}\mu_l\mu_m e^{-\gamma(l-m)^2}.
\]
If \(\gamma/\ee^2\to u<\infty\), weak convergence and continuity on the compact square give
\begin{equation}\label{eq:survival}
 F_p(\gamma)\ \longrightarrow\
             \iint e^{-u(t-t')^2}\dd\nu(t)\dd\nu(t').
\end{equation}
If \(\gamma/\ee^2\to\infty\), bound above by each fixed positive \(u\) and then let \(u\) increase. The diagonal has zero product measure since \(\nu\) has no atoms. The limit is zero. Hence the unconditional survival scale is \(p^{-2}\), far above \eqref{eq:gcoh}.

The channel has generator \(-[\widehat l,[\widehat l,\cdot]]\). Subtracting \(N/2\) from \(\widehat l\) in both commutators and integrating the trace norm on the evolved positive state gives
\begin{equation}\label{eq:norm}
 \|\mathcal{D}_\gamma(\rho)-\rho\|_1\le\gamma N^2 .
\end{equation}
A separate bound holds for observables of bandwidth \(b_0\) in \(Z\),
\begin{equation}\label{eq:bandwidth}
 \|\mathcal{D}_\gamma^*(O)-O\|\le
                    2\gamma\|O\|\sum_{n=1}^{b_0} n^2 .
\end{equation}
Extract a fixed subdiagonal by Fourier averaging unitary conjugations. This map has norm at most one. Sum the two signs using \(1-e^{-\gamma n^2}\le\gamma n^2\). In particular fixed trace words change by \(O(\gamma)\) when their factors have fixed bandwidth and bounded norm. Every block diagonal observable is exactly preserved. With extra spectator multiplicities the entire state internal to a given order is preserved after conditioning on that order.

\subsection{An incompatible trace really changes}
For the other meridian, \(Y\) is tridiagonal in the \(Z\) basis, with diagonal \(d_l\) of \eqref{eq:jac}. Indeed \(Z=B_Y^{-1}XB_Y\) where \(B_Y=\sum H_l P_l^Y\) commutes with \(Y\). The \(Y\) expectation at zero strength is \(y_\mathrm{in}=2\cos a<0\). Only its first off-diagonal changes, so
\begin{equation}\label{eq:change}
 \vev Y_\gamma-y_\mathrm{in}=(1-e^{-\gamma})\left(\sum_l\mu_l d_l-y_\mathrm{in}\right)>0
                      \qquad(\gamma>0).
\end{equation}
Here and below \(\vev Y_\gamma=\Tr[Y\mathcal{D}_\gamma(\rho)]\). The sum tends to \(c_\infty\sqrt{2(1-c_\infty)}\), since \eqref{eq:weak} gives the average of \(1/(2-b-b\cos\varphi)\) as \(1/(2\sqrt{1-b})\) by the tangent half-angle substitution. Preservation of all compatible populations does not imply preservation on a crossing cut.

The initial mean of \((Y-y_\mathrm{in})^2\) is zero. Its bandwidth two and \eqref{eq:bandwidth} give a mean square shift \(O(\min(\gamma,1))\). Put \(x(y)=\arccos(y/2)\). Although the derivative can diverge at an endpoint, the base point stays in the interior and
\[
 |x(y)-a|\le C|y-y_\mathrm{in}|,\qquad
 |x(y)-a-x'(y_\mathrm{in})(y-y_\mathrm{in})|\le C|y-y_\mathrm{in}|^2
\]
uniformly on the spectrum. Use a fixed interior neighborhood for Taylor's formula and compactness on its complement. The same holds for \(x(y)^2\). Thus the mean angle and mean squared angle change by \(O(\min(\gamma,1))\). The assigned minimum energy in one orientation of a newly resolved primary is
\[
 h_\mathrm{min}(x)=\frac{1+1/p}{4}
                     \left(\frac{4x^2}{\ee^2}-1\right)
                  -\frac12\left(\frac{2x}{\ee}-1\right).
\]
Its mean change is bounded by \(Cp^2\min(\gamma,1)\) in the original dimensionless units. This is a prospective energy reading on another cut. It excludes energies of unresolved descendants and is distinct from the work at the meter.

\subsection{A small unconditional disturbance with a large relative effect}
Set \(\gamma=p^{-3}\). Equations \eqref{eq:norm} and \eqref{eq:change} imply a probability \(O(p^{-1})\) to leave the initial eigenline and an \(O(p^{-3})\) change in its mean trace. The estimated change in mean minimum energy is \(O(p^{-1})\). In the same units of probability as \eqref{eq:coh}, Theorem \ref{th:law} gives
\begin{equation}\label{eq:example}
 \cP_p(p^{-3})\sim \frac{\pi^2 c_1^2}{2\sin^2 a_\infty}\,p^{-5}.
\end{equation}
There is no discontinuity in an unconditioned expectation of a bounded operator. Even an effect small in absolute units can be exponentially large when divided by the probability of the original selection.

\begin{corollary}[Counting independent disk trials]\label{cor:trials}
For a binary pass test of probability \(0<P<1\), use the sample proportion from independent, identically prepared trials. At fixed relative root mean square tolerance \(\varepsilon>0\), the least number of trials for this estimator is
\[
 n_{\rm trials}=\left\lceil\frac{1-P}{P\varepsilon^2}\right\rceil
 =\begin{cases}
 \Theta\!\left(p\,e^{2pV(a)/\pi}\right)&\text{coherent},\\
 \Theta(p^5)&\gamma=p^{-3},\\
 \Theta(p/\log p)&\text{complete record}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
The sample proportion is unbiased with variance \(P(1-P)/n_{\rm trials}\). Divide by \(P^2\) and apply \eqref{eq:coh}, \eqref{eq:example} and \eqref{eq:sharp}.
\end{proof}
Every preparation counts, including failures. For comparison, Combes et al.\ \cite{CFJC} analyze success weighting in probabilistic parameter estimation. Our count concerns direct frequency estimation for one event. It gives no general bound for collective measurements or coherent access to the preparation. If the twelve-end closures are realized by a further normalized filter with conditional acceptance \(D_j^{-8}\) on disk successes, replace \(P\) by \(D_j^{-8}P\). The squared amplitude alone does not specify such a filter.

\section{What does erasing the record restore?}\label{sec:erase}
There are two operations we might try to undo. One is the entanglement with the pointer. The other is the phase difference that made the transition unlikely in the first place. The distinction is visible even with an ideal detector.
\subsection{A joint inverse}
Let \(\ket0\) be the initial detector state and
\[
 V_D=\sum_l P_l\otimes V_l,\qquad
 V_l\ket0=\ket{d_l},\qquad
 \langle d_m|d_l\rangle=e^{-\gamma(l-m)^2}.
\]
One realization has \(V_l=e^{-\ii\sqrt{2\gamma}\,l k_D}\) with mean-zero Gaussian momentum \(k_D\) of variance one. Use a pure state whose momentum density is this Gaussian. Tracing the detector gives \eqref{eq:channel}. After the final projection its unnormalized wave is
\(H_j^{-2}\sum_l\mu_l H_l\ket{d_l}\).
Its squared norm is exactly \eqref{eq:prob}. The distinction between storing a path label and testing a complementary detector variable is central to quantum eraser experiments \cite{SD}.

\begin{corollary}[Single-shot pointer discrimination]\label{cor:ptr}
Give the observer one of two known pointer states, with equal prior probabilities, before the system is tested. With \(\rho_l^D=\ket{d_l}\bra{d_l}\), the optimal probability of guessing correctly is \((1+D_{\rm ptr}(l,m))/2\), where
\[
 D_{\rm ptr}(l,m)=\tfrac12\|\rho_l^D-\rho_m^D\|_1
   =\sqrt{1-e^{-2\gamma(l-m)^2}}\le\sqrt{2\gamma}\,|l-m|.
\]
At \(\gamma=p^{-3}\) even the best separated pair has distance
\(\sim(9\sqrt2/25)p^{-1/2}\). The unconditioned state changes by
\(O(p^{-1})\) in trace norm and its pass probability rises from order
\(p^{-1}e^{-2pV(a)/\pi}\) to order \(p^{-5}\).
\end{corollary}
\begin{proof}
On the span of the two vectors the difference \(A=\rho_l^D-\rho_m^D\) has trace zero and
\(\Tr A^2=2(1-|\langle d_m|d_l\rangle|^2)\).
Its nonzero eigenvalues, if present, are opposite. The success probability of the decision effect \(0\le E\le1\) is
\((1+\Tr EA)/2\), maximized by projecting onto the positive eigenspace.
Use \(1-e^{-x}\le x\) for \(x\ge0\). The largest separation is
\(N=9p/25-2\), so the asymptotic follows by expanding as \(2\gamma N^2\to0\).
The system estimates are \eqref{eq:norm}, \eqref{eq:coh} and \eqref{eq:example}.
\end{proof}
At the still smaller strength \(\gamma_\mathrm{coh}\), \eqref{eq:gcoh}
gives \(\max D_{\rm ptr}=O(p^{3/2}e^{-pV(a)/\pi})\), while the ratio of
pass probabilities tends to two. This comparison concerns one binary
decision on the specified pure pointer. It gives no estimate of the information
in repeated readouts or in the pointer conditioned on success.

Apply \(V_D^\dagger\) on the cut and the complete record before testing \(P_j^X\). The state returns to \(\ket{y_j}\ket0\) branch by branch. This restores all subsequent probabilities, including the exponentially small \(\pzero\), without selecting a detector outcome. If a unitary \(W\) intervenes, the inverse that retains the effect of \(W\) is \(W V_D^\dagger W^{-1}\). An unmodified return switch suffices if the interaction is unchanged in this interaction picture.

Figure~\ref{fig:inverse} compares the two protocols in the absence of intervening dynamics.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=latex,
 gate/.style={draw,minimum width=1.02cm,minimum height=1.34cm},
 test/.style={draw,minimum width=1.02cm,minimum height=.63cm}]
 \foreach \dy/\result in {0/{\cP_p(\gamma)},-2.02/{\pzero}}{
  \begin{scope}[yshift=\dy cm]
   \node[anchor=east] (in) at (0,.4) {\(\ket{y_j}\)};
   \node[anchor=east] (det) at (0,-.4) {\(\ket{0}_D\)};
   \node[gate] (U) at (1.44,0) {\(V_D\)};
   \node[test] (P) at (6.85,.4) {\(P_j^X\)};
   \draw (in.east)--(U.west |- in) (det.east)--(U.west |- det);
   \ifdim\dy pt=0pt
    \node[test] (T) at (4.14,-.4) {\(\mathrm{Tr}_D\)};
    \draw (U.east |- in)--(P.west) (U.east |- det)--(T.west);
   \else
    \node[gate] (V) at (4.14,0) {\(V_D^\dagger\)};
    \draw (U.east |- in)--(V.west |- in) (U.east |- det)--(V.west |- det);
    \draw (V.east |- in)--(P.west) (V.east |- det)--(6.34,-.4) node[right] {\(\ket{0}_D\)};
   \fi
   \draw[->] (P.east)--++(1.04,0) node[right] {\(\result\)};
  \end{scope}
 }
\end{tikzpicture}
\caption{Two protocols with the same final test. The upper protocol
traces out the detector. The lower applies the joint inverse while both
registers are accessible. The quantities on the right are pass probabilities.}
\label{fig:inverse}
\end{figure}

For independent Gaussian registers let \(b_i\) be their net translation coefficients, including attempted inverses on the same coordinates. Their overlaps multiply, giving
\begin{equation}\label{eq:rem}
 \gamma_\mathrm{rem}=\tfrac12\sum_i b_i^2 .
\end{equation}
Thus a record copied to an inaccessible register can defeat the inverse on the original register. For one remaining mismatch \(\delta b\) tending to zero, relative recovery of \(\pzero\) to \(1+o(1)\) requires and suffices that
\[
 |\delta b|\ll 2D_j |A_j|/c_1 .
\]
Here \(\ll\) means a ratio tending to zero. Necessity and sufficiency follow from the positive terms in Theorem \ref{th:law} and \eqref{eq:gcoh}. The polynomial condition \(|\delta b|=o(p^{-1})\) would already suffice to recover the input in trace norm. These precision requirements concern different observables.

\subsection{Deletion, a selected port and deterministic feedback}
For any trace-preserving map \(\mathcal{E}\) on the detector,
\[
 \Tr_D[(1\otimes\mathcal{E})\rho_{SD}]=\Tr_D\rho_{SD}.
\]
Pair both sides with a system observable and use \(\mathcal{E}^*(1)=1\). Discarding, resetting or unitarily changing the detector alone cannot change the later unconditioned system statistics. Changing the record after the final test cannot change the already measured success probability.

For a sharp record use orthogonal states \(\ket l\), \(0\le l\le N\). Write \(m=N+1\), \(s_h=2\pi h/m\) and take the Fourier ports \(\ket{h}_{\!F}=m^{-1/2}\sum_l e^{-\ii l s_h}\ket l\). Port \(h\) has Kraus operator \(m^{-1/2}e^{\ii s_h\widehat l}\), hence probability \(1/m\) for every input. Retaining port zero alone gives conditional success \(\pzero\) and joint success \(\pzero/m\). Applying the appropriate inverse rotation at every port before the final projection restores the original state unconditionally. This uses the environment result to correct the system. It is the random unitary case of environment-assisted recovery \cite{GW,BCD}. In arbitrary dimension the explicit Fourier decomposition here supplies the correcting unitaries. We need no general reversibility assumption for dephasing channels.

\subsection{A phase echo gives a different answer}
Insert the diagonal operator \(E_Z=\sum_l\bar H_l P_l\) in the coherent experiment. The amplitude becomes \(H_j^{-2}\sum_l\mu_l=H_j^{-2}\) by \eqref{eq:identity}, so the pass probability is one. The echo removes the original phase variation. The joint inverse above removes the meter entanglement and restores the original phase variation.

For the real-time convention of \cite[Section 2]{I} the eigenvalues of the echo have a clock test. At \(\Re z>0\) and odd \(r=2l+1\) the normalized return at slip \(\delta\) is
\[
 \mathcal{R}_r(z,\delta)=e^{-(1+1/p)(r^2-1)z/2}
                   \frac{\cosh(rz)-\cos(r\delta)}{\cosh z-\cos\delta}.
\]
The uniform average of this calibrated ratio over \(\delta\) has the quotient \(\sinh(rz)/\sinh z\) in place of the last factor, by averaging the two finite geometric sums. At \(z=\ii\pi/2\) that quotient is \((-1)^l\). The other factor gives \(e^{-\ii\theta l(l+1)}\), since \(l(l+1)\) is even. This implements \(\bar H_l\) at the level of the ordered return. The average is of normalized responses. A ratio of separately averaged raw traces requires a separate calibration.

\section{Can the meter operate at zero net work?}\label{sec:collar}
A unitary dilation of a channel gives no stress tensor by itself. We give an explicit auxiliary system in the prescribed real Einstein sector. The construction requires a retained marked collar, matching of its central winding to the quantum primary, a translational detector measure and a degenerate free pointer. These are substantial restrictions.

\subsection{Reading one side of the constraint}
Work on the oriented free cylinder \(I\times S^1\) of the third cut with the same empty reference. At a regular degree \(r=2l+1\) the phase of the derivative of \(F=e^{\ii r f(\varphi)}\) with \(z=e^{\ii\varphi}\) is \(\chi=r f(\varphi)-\varphi\bmod 2\pi\). The lift \(f\) has degree one. Then
\begin{equation}\label{eq:degree}
 w=\dd\chi/(4\pi),\qquad \oint w=l .
\end{equation}
This is the value on one side. The difference of the two sides vanishes on sewing, so coupling to that constraint would give a null signal.

There is a version directly in the real spatial metric and momentum. Choose oriented spatial coframe columns \(E_i\), solve the spatial torsion equations for the connection \(\omega_i\) from these columns and their conjugate data, and use \(A_i=\omega_i+E_i/\ell\) in a real spin frame. This is a derived connection. Its radial curvature represents the Einstein constraints after eliminating torsion. For instance in a radial frame \(\partial_\rho G=G A_\rho\), the angular matrix \(v=G A_\varphi G^{-1}-(\partial_\varphi G)G^{-1}\) has \(\partial_\rho v=G\mathcal{F}_{\rho\varphi}(A)G^{-1}\). Thus the angular development is constant under this identification in a regular constrained band. The sign of the polar rotation is fixed by the empty plateau.

Write \(U(x)\) for the ordered real angular development starting at the identity, with \(U(x+2\pi)=M U(x)\). The odd central endpoint is \(M=-1\). In an open neighborhood where the real logarithm \(Y_0=\log(-M)\) is defined near zero, put
\[
 \begin{gathered}
 \widetilde U(x)=e^{-xY_0/(2\pi)}U(x),\qquad
 \alpha\begin{pmatrix}a&b\\c&d\end{pmatrix}=\tfrac12[a+d+\ii(b-c)],\\
 e^{\ii\chi(x)}=e^{-\ii x}
  \left(\frac{\alpha(\widetilde U(x))}{|\alpha(\widetilde U(x))|}\right)^2 .
 \end{gathered}
\]
The corrected development is antiperiodic, and \(4|\alpha|^2=4+(a-d)^2+(b+c)^2\) at determinant one. Thus the phase is well defined. At a uniform plateau \(2\arg\alpha=r x\) on the lift. Its degree persists on the real component. A small smooth variation of the metric or its momentum changes \(w\) by an exact form. Changing the frame also on the empty reference removes a common frame winding. Crossings of a degree-changing event or zeros on a general complex contour are outside this construction.

\subsection{An auxiliary action on the collar}
The action below is local in the auxiliary fields and the closed form \(w\). Its realization via \(U(x)\) uses ordered transport and the return around the whole circle. We make no claim of a pointwise local coupling to unrestricted metric variables.

Take a real one-form \(a_D\) modulo exact forms, a real scalar \(k_D\), and a switch \(\zeta=\zeta(\tau)\) constant near the two ends. Use orientation \(\dd\tau\wedge\dd\varphi\) and action
\begin{equation}\label{eq:meter}
 S_D=\int k_D(\dd a_D-\dd\zeta\wedge w),\qquad
 a'_D=a_D-\zeta w,\qquad S_D=\int k_D\,\dd a'_D .
\end{equation}
The field translation uses \(\dd w=0\) and has Jacobian one with the chosen detector measure. It respects the gauge quotient. Variation gives \(\dd k_D=0\) and
\(Q_D^\mathrm{out}-Q_D^\mathrm{in}=l\Delta\zeta\), where \(Q_D=\oint a_D\). The nonconstant angular modes of \(k_D\) are constrained by the time component of \(a_D\), the exact modes of \(a_D\) divide out, and the remaining canonical pair has one-form \(k_D\,\dd Q_D\). Relative to the free detector no determinant depending on the gravitational variables remains. A change \(w\mapsto w+\dd\xi\) is absorbed by \(a_D\mapsto a_D-\xi\dd\zeta\), leaving both endpoint coordinates fixed. Thus on this component, at fixed degree, smooth interior variations of the gravitational fields give no additional bulk stress after the auxiliary constraints are imposed. This is a statement about the regular open collar with the specified measure and endpoint data. It does not erase the boundary translation.

Take \(H_D^\mathrm{free}=0\) and a time-independent free collar Hamiltonian commuting with the spectral projections of \(\widehat l\). The only extra Hamiltonian is
\[
 H_\mathrm{int}(\tau)=\dot\zeta(\tau)\widehat l\,k_D .
\]
All its values commute with each other and with the free Hamiltonian. At both ends \(H_\mathrm{int}=0\). In a two-energy-measurement test \cite{TLH} the added work therefore has unit probability at zero on each input energy eigenspace. Performing an extra initial energy projection in the interference experiment could itself destroy coherence. The actual switch power is \(\ddot\zeta\,\widehat l\,k_D\), whose time integral vanishes for each \(l,k_D\). For a unit-variance Gaussian momentum and \(\Delta\zeta=\sqrt{2\gamma}\) the induced operation is precisely the one in Section \ref{sec:erase}. At fixed smooth switching profile the root-mean-square interaction energy and the integral of the root-mean-square power are bounded by \(C p\sqrt\gamma\). Both tend to zero for the example \eqref{eq:example}. A reversal on the same accessible pointer implements the joint inverse.

There is a stability qualification. For \(k_D\) with spectrum \(\mathbb R\),
any sector \(l\ne0\) has an interaction unbounded below whenever
\(\dot\zeta\ne0\). A degenerate free pointer gives no compensating term.
The translations are well-defined unitaries by the spectral theorem, and
the Gaussian input has the moments used above. Neither fact gives a stable
material realization of the switched Hamiltonian.
The balance says nothing about the support, clocks, battery or irreversible reset of an ordinary material apparatus. No independent matter model with those costs has been assumed. In particular the response \eqref{eq:change} remains present on an intersecting cut.

\subsection{Finite memory and a nonlinear scale}
A bounded finite generator also suffices for the endpoint channel. The first \(2N\) real Fourier moments of \(k_\gamma\) belong to the convex hull of
\((\cos s,\sin s,\ldots,\cos Ns,\sin Ns)\). Removing an affine dependence whenever there are more than \(2N+1\) points gives a mixture of at most \(2N+1\) of them. Compactness gives the same statement for a continuous average. With eigenvalues \(s_h\in[0,2\pi]\), memory amplitudes \(\sqrt{w_h}\) from this mixture and \(\Delta\zeta=1\), all required overlaps are exact. The inverse can use \(2\pi-s_h\) since \(l\) is integral. At complete resolution \(N+1\) equally spaced values with uniform weights suffice. This controls the spectrum of the memory generator, not the product with the order operator. For fixed \(p\) and a bounded switch rate the interaction norm is at most \(2\pi N|\dot\zeta|\). This replacement reproduces the reduced endpoint channel. It need not reproduce the continuous pointer trajectory, the Gaussian power estimates or the local auxiliary field action.

For the next test a calibrated reading \(F(l)\) is needed without first storing an orthogonal label \(l\). Choose a time-independent closed one-form \(\omega\) of unit angular period. Replace \eqref{eq:meter} by
\begin{equation}\label{eq:nonlinear}
 \begin{aligned}
 S_D={}&\int k_D\,\dd a_D-\int k_D F(\lambda_D)\dd\zeta\wedge\omega\\
       &+\int\dd\tau\,\dd\varphi\,
          \{b(\partial_\varphi v+\lambda_D\omega_\varphi-w_\varphi)
                                     +c'\partial_\varphi \lambda_D\}.
 \end{aligned}
\end{equation}
These real auxiliary scalars are periodic. Remove the unused angular constants of \(v,c'\). At each time the \(c'\) integral makes \(\lambda_D\) constant on the circle. The mean equation of \(b\) then gives \(\lambda_D=l\). Its nonzero modes fix \(v\) as the zero-mean primitive of \(w_\varphi-l\omega_\varphi\). At a finite cutoff preserving the mean, the two nonzero-mode determinants are both those of \(\partial_\varphi\) on mean-free functions. The integrated zero-mode coefficient is one. All are independent of \(F,l\) and the metric. Translation of \(a_D\) by \(\zeta F(l)\omega\) now leaves the free action and the endpoint shift by \(F(l)\Delta\zeta\). Exact variations of \(w\) only change the solved primitive. In this model the nonlinear and linear calibrations can consequently be compared with the same normalized detector and free stress.

\section{Is the inferred length universal?}\label{sec:calib}
Can the meter read out a geometric quantity without first being told the answer? We start with a scale fixed by the trace of the measured curve. In a separate experiment we ask whether three nearly identical readings on the real spectrum imply the same length.

\subsection{A meter fixed by the trace}
For a real scale \(f\) on \([0,\pi]\) put \(F(l)=f(t_l)\) in \eqref{eq:nonlinear} and take \(\Delta\zeta=\sqrt{2u}\). Its channel and probability are
\begin{align}
 \mathcal{E}_u^f(\sigma)&=\sum_{l,m}\exp[-u(f(t_l)-f(t_m))^2]P_l\sigma P_m,
                                                       \label{eq:calibrated}\\
 \cP_u^f&=\sum_{l,m}\mu_l H_l\mu_m\bar H_m
                         \exp[-u(f(t_l)-f(t_m))^2].\nonumber
\end{align}
The angle scale \(f_{\rm lin}(t)=t\) gives \(\gamma=u\ee^2\) in \eqref{eq:channel}, since the half step cancels in a difference. Fixed \(u\) probes vanishing dephasing in the integer variable. Fixed positive \(\gamma\) requires \(u\) growing as \(p^2\). At fixed \(p\) each strictly increasing calibration resolves the same orders as \(u\to\infty\).

Now couple the pointer directly to \(1-Z/2\). The scale \(f_{\rm tr}(t)=1-\cos t\) is fixed, strictly increasing on \([0,\pi]\) and even entire. We can therefore follow it along both ordered contours. At the dominant pair of points in \eqref{eq:saddle} the two readings differ by
\[
 f_{\rm tr}(t_0)-f_{\rm tr}(\bar t_0)
 =\cos\bar t_0-\cos t_0=-2\ii\Delta .
\]
Its square is negative. This is why a Gaussian suppressing every off-diagonal term on the real spectrum can enhance the success probability by a factor \(e^{4u\Delta^2}\).

\begin{corollary}[Response of \(1-Z/2\)]\label{cor:trace}
For each fixed \(U_*>0\), uniformly for \(0\le u\le U_*\),
\[
 \frac{\cP_u^{f_{\rm tr}}}{\pzero}
     =e^{4u\Delta^2}\big[1+O_{U_*}(u\sqrt{\ee})\big],
 \qquad \Delta^2=-\det G(a).
\]
Here \(a\) is the angle at the current \(p\).
\end{corollary}
\begin{proof}
Use the product of \eqref{eq:contour} with its conjugate, as in
Appendix~\ref{app:cal}. The multiplier
\(M(t,z)=\exp[-u(\cos z-\cos t)^2]\) is entire and even in
each variable separately. Thus the two residue identities apply in succession.
For \(t,v\in\Gamma\) their four terms use \(t\) or \(\bar t\) in the
first slot and \(\bar v\) or \(v\) in the second. Only the primary
pair has no extra loss. Its center is \((t_0,\bar t_0)\), where
\(\cos\bar t_0-\cos t_0=-2\ii\Delta\) by \eqref{eq:saddle}.
Write \(M_0=e^{4u\Delta^2}\).

Subtract \(M_0\) times the exact unweighted probability. On the compact
paths \(|M-M_0|\le C_{U_*}u\) by differentiation in \(u\).
All pairs with a reflection and the exterior of fixed central
neighborhoods therefore contribute \(O_{U_*}(u e^{-(4V(a)+\kappa)/\ee})\)
for some \(\kappa>0\), by the strict gaps in \cite[Section 7.5]{I}.
On the central horizontal segments write \(t=t_0+x,\ z=\bar t_0+y\).
Bound the first derivatives of \(M\) there by \(C_{U_*}u\).
The absolute remainder on these segments is at most
\[
 C_{U_*}u e^{-4V(a)/\ee}
 \int_{\mathbb R^2}(|x|+|y|)e^{-b(x^2+y^2)/\ee}\,\dd x\,\dd y
 =O_{U_*}(u\ee^{3/2}e^{-4V(a)/\ee})
\]
with \(b>0\), using the bounded local densities of Appendix~\ref{app:cal}.
Divide by \eqref{eq:coh}, of order \(\ee e^{-4V(a)/\ee}\), and use \(M_0\ge1\).
\end{proof}
With \(a=t_j\) at the current \(p\), \eqref{eq:coh} and Corollary~\ref{cor:trace} give
\[
 \pzero=|U_{jj}|^2\sim
    \frac{\sin^2 a}{p\Delta}\,e^{-2pV(a)/\pi},
 \qquad
 \frac{\cP_u^{f_{\rm tr}}}{\pzero}\sim e^{4u\Delta^2},
 \qquad \Delta^2=-\det G(a).
\]
The Gram determinant enters the prefactor of the coherent probability through \(1/\Delta\). It enters the exponent of the relative response to this meter through \(\Delta^2\). For bounded \(u\) the multiplier is finite, so both probabilities have the same decay rate \(2V_\infty/\pi\) per unit \(p\). Both events remain exponentially rare in the independent trials of Corollary~\ref{cor:trials}. Choosing this scale requires no knowledge of the saddle. Its response alone does not provide an unbiased estimate of a real length.

\subsection{Three meters with a common limiting scale}
Could a calibration error too small to resolve on any individual order spoil a length measurement? Keep the state, test and reference amplitudes fixed. For any two calibrations,
\begin{equation}\label{eq:diamond}
 \|\mathcal{E}_u^f-\mathcal{E}_u^{\tilde f}\|_\diamond
       \le2\sqrt{2u}\,\|f-\tilde f\|_\infty .
\end{equation}
Use the same real random parameter \(y\) of variance \(2u\) for both conjugations. The unitary difference is bounded by \(|y|\|f-\tilde f\|_\infty\). Expand the difference of conjugations in two terms and average. The bound holds with an arbitrary spectator and every trace-class input of norm one.

The trace scale stays a fixed distance from \(f_{\rm lin}\) in supremum norm on the full interval. We set it aside for the next comparison. Our three meters now read the angle itself and two smooth approximations to it. The first approximation rounds the corner of the even extension \(|t|\) at the origin. The second is deliberately adjusted at the complex saddle.
Take \(n=\lfloor d_0 L_p\rfloor\), with \(d_0>0\) sufficiently small and fixed. Define
\begin{equation}\label{eq:g1}
 g_n(t)=t\erf(\sqrt n\,t).
\end{equation}
This even entire function is strictly increasing for \(t>0\), with distance at most \(C/\sqrt n\) from the linear scale on the positive interval. No saddle parameters enter it. For the third meter write \(t_0^2=\xi-\ii\eta\) from \eqref{eq:saddle}. We have \(0<\xi<\pi^2,\ \eta>0\), as checked in Appendix \ref{app:cal}. Choose fixed \(B_0,m_0\) so that
\[
 H(z)=\frac{(z-\xi)^2+\eta^2}{B_0},\qquad R(z)=1-(1-H(z))^{m_0}
\]
satisfy \(0<\delta_0\le H\le1,\ 3/4\le R\le1\) on \([0,\pi^2]\), uniformly for large \(p\). Set
\begin{equation}\label{eq:g2}
 \begin{gathered}
 B_n(z)=\frac{\int_0^z r^n(1-r)^n\dd r}{\int_0^1 r^n(1-r)^n\dd r},\\
 \widetilde g_n(t)=g_n(\sqrt\xi)+[g_n(t)-g_n(\sqrt\xi)]B_n(R(t^2)).
 \end{gathered}
\end{equation}
Here \(B_n\) is a polynomial unrelated to \(B(t)\). On the measurement interval its derivative is the sum of \(g_n' B_n\) and a nonnegative term, since the signed difference from \(g_n(\sqrt\xi)\) has the sign of \(R'(t^2)\). The two rounded scales differ by \(O(\sqrt n(3/4)^n)\) on the real interval. This follows from the tail of the integral in \eqref{eq:g2} and its lower bound on a central interval of width \(O(n^{-1/2})\).

\begin{proposition}[Nearness before postselection]\label{prop:cal}
Fix \(0<\alpha<1\). Uniformly for \(0\le u\le L_p^\alpha\), the three channels have pairwise diamond distance \(O(\sqrt{u/n})=o(1)\). Nevertheless
\begin{equation}\label{eq:rel}
 \frac{\cP_u^{g_n}}{\pzero}=e^{u\Lambda_0^2}[1+o(1)],\qquad
 \frac{\cP_u^{\widetilde g_n}}{\pzero}=1+O(e^{-c_2 L_p^2})
\end{equation}
for a fixed \(c_2>0\). For fixed \(u>0\), or \(u=L_p^\alpha\), the linear calibration gives instead
\begin{equation}\label{eq:lin}
 \cP_u^{f_\mathrm{lin}}\sim c_1^2\ee^2u/(2D_j^2).
\end{equation}
\end{proposition}
The distance estimate follows from \eqref{eq:diamond}. Equation \eqref{eq:lin} follows from Theorem \ref{th:law}. Appendix \ref{app:cal} proves \eqref{eq:rel}, retaining both ordered contours and the exponential remainder. At their centers \(t_0,\bar t_0\) the squared difference is \(-\Lambda_0^2\) for the first rounded scale up to exponentially small error in \(n\). This explains the positive sign in the response even though the exact multiplier has modulus at most one on every real order pair. The second scale has a zero of order \(n+1\) in its difference from a common real constant at both centers. The linear reading cannot be continued to an even holomorphic function through the origin while agreeing with \(t\) on any open positive interval. Its one-sided endpoint is physically visible.

For a fixed final effect the difference of two success probabilities is at most half the diamond distance, by the variational formula for trace distance. Dividing by \(\pzero\) loses exponential precision. The tuned scale in \eqref{eq:g2} exhibits that loss explicitly. No claim about the prevalence of such scales in a family of physical detectors follows from this example.

\clearpage

\begin{table}[!htbp]
\centering
\caption{Four calibrations at fixed \(u>0\) as \(p\to\infty\). Each entry in the last column is the leading \emph{absolute} probability of passing the disk test. The ratio of the exact probability to the entry tends to one.}
\label{tab:meters}
\small
\renewcommand{\arraystretch}{1.38}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Reading & Scale \(f(t)\) & Success probability \(\cP_u^f\) \\
\midrule
Trace & \(f_{\rm tr}(t)=1-\cos t\) & \(\pzero\,e^{4u\Delta^2}\) \\
\midrule
Angle & \(f_{\rm lin}(t)=t\) & \(c_1^2\ee^2 u/(2D_j^2)=\Theta(p^{-4})\) \\
Rounded angle & \(g_n(t)\) in \eqref{eq:g1} & \(\pzero\,e^{u\Lambda_0^2}\) \\
Saddle-adapted angle & \(\widetilde g_n(t)\) in \eqref{eq:g2} & \(\pzero\) \\
\bottomrule
\end{tabular*}
\end{table}

In the last three rows of Table~\ref{tab:meters} the scales approach one another uniformly on the real interval and their channels approach one another in diamond norm. Yet the first of these three probabilities is polynomially small and the other two are exponentially small, with different multipliers. The trace row is an independent comparison.

\subsection{Control cost and what the length test measures}
All three scales have bounded derivatives on the real interval uniformly in \(n\). For \eqref{eq:g1} the added derivative is \(2\sqrt n\,t e^{-nt^2}/\sqrt\pi\). For \eqref{eq:g2} the tail derivative has size \(O(\sqrt n(3/4)^n)\). The argument for \eqref{eq:bandwidth} then gives, for a common Lipschitz constant \(C\),
\[
 \|(\mathcal{E}_u^f)^*O-O\|\le
                   2 C^2 u\ee^2\|O\|\sum_{m=1}^{b_0}m^2 .
\]
On one fixed off-diagonal the input sectors are mutually orthogonal, and so are the output sectors. The operator norm of their direct sum is the largest block norm. This is why bounding the entries on it suffices even for a nonlinear scale. The incompatible mean minimum energy changes by \(O(u)\) when \(u\ee^2\) is small, as in Section \ref{sec:back}. For \eqref{eq:nonlinear} the root-mean-square interaction energy and the time integral of the root-mean-square power are both \(O(\sqrt u)\). For the difference of two controls these bounds improve to \(O(\sqrt{u/n})\).

At \(u=\ee\) all these costs vanish. The two rounded relative probabilities are \(1+\ee\Lambda_0^2+o(\ee)\) and \(1+O(e^{-c_2L_p^2})\), while the linear probability is asymptotic to \(c_1^2\ee^3/(2D_j^2)\). At \(u=L_p^\alpha\) even the survival probabilities of all three tend to zero by \eqref{eq:survival} and \eqref{eq:diamond}, yet their selected probabilities obey the very different laws above. A length can thus be read by a specified unselective test with the original final projection. Its value is not forced on every nominally similar meter by closeness on the real spectrum.

\section{Does the local curvature change?}\label{sec:curvature}
\subsection{A rectangle attached to a material clock}
The relational question is which surface is compared when the state changes. In the terminology of constrained observables \cite{Dit}, material readings specify the event at which the geometric quantity is evaluated. We fix the clock and the construction of the surface before conditioning on success.
A vanishing Gram determinant tests a degeneration of an auxiliary simplex. A test of the local curvature needs a physical area. Use a regular segment of one of the original twelve spinless lines on the incoming side. Fix the proper time from the same marked end, away from the common vertex and any switching region. Transport a rest frame without rotation and tie the angular zero to a marked ray. Take the orthogonal fan of spacelike normal geodesics at that time. Fix proper radii \(0<r_1<r_2\) and a tangent-cone angle \(0<\delta\psi<\pi\). Use the same proper angular aperture in each trial. Holding a fraction of a changing circumference fixed would change this ruler. The polar rectangle in Figure~\ref{fig:fan} stays inside a normal chart and avoids the line itself, all other sources and the detector.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \draw[thin,dashed] (-26:2.42)--(0,0)--(26:2.42);
 \fill (0,0) circle (1.35pt) node[left] {\(O\)};
 \draw[thin] (-26:.88) arc (-26:26:.88);
 \node at (1.4,0) {\(\delta\psi\)};
 \draw[directed] (-26:2.42)--(-26:4.46);
 \draw[directed] (-26:4.46) arc (-26:26:4.46);
 \draw[directed] (26:4.46)--(26:2.42);
 \draw[directed] (26:2.42) arc (26:-26:2.42);
 \node[above left] at (26:2.42) {\(r_1\)};
 \node[above left] at (26:4.46) {\(r_2\)};
 \node at (3.37,0) {\(\cA\)};
\end{tikzpicture}
\caption{The polar rectangle based on rays from the material clock \(O\).
The arrows orient the loop for the return angle \(\Theta\). Its area
\(\cA\) and the radii are measured in the physical metric. The loop excludes
the conical core.}
\label{fig:fan}
\end{figure}

In three-dimensional vacuum gravity \(R_{\mu\nu}=-2g_{\mu\nu}/\ell^2\). The Riemann tensor is algebraically determined by Ricci, giving constant sectional curvature. In rest coordinates near the line,
\begin{equation}\label{eq:fan}
 \dd s^2=-\cosh^2(r/\ell)\dd\tau^2+\dd r^2+F(r)^2\dd\psi^2,
 \qquad F(r)=\ell\sinh(r/\ell).
\end{equation}
The two Jacobi fields in the angular and time directions solve \(J''=J/\ell^2\) with respective initial data \((0,1)\) and \((1,0)\). The angular period is \(2\pi(2j+1)\), while the local proper aperture is independently specified. Each fixed-time section is totally geodesic.

Use the spacetime Levi-Civita connection for transporting the tangent direction. In the orthonormal spatial coframe \(\dd r,F\dd\psi\) its component is \(\omega^2{}_1=F'(r)\dd\psi\). Follow the returned angle continuously from a small loop. One obtains two readings
\begin{equation}\label{eq:curv}
 \begin{aligned}
 \Theta&=-\delta\psi\,[F'(r_2)-F'(r_1)],\\
 \cA&=\delta\psi\int_{r_1}^{r_2}F(r)\dd r
       =\ell^2\delta\psi[\cosh(r_2/\ell)-\cosh(r_1/\ell)],\\
 K_\mathrm{loop}&=\Theta/\cA=-1/\ell^2 .
 \end{aligned}
\end{equation}
A flat development connection in the same regular region instead gives trivial return on a contractible loop. Including a source or a newly opened core would probe a distributional term as well.

\subsection{A constraint test and its order of quantization}
On a general spacelike slice with second fundamental form \(k\), Gauss' equation with timelike normal and the vacuum Hamiltonian constraint give
\[
 K_\parallel=\tfrac12\,[{}^{(2)}R+(\tr k)^2-k_{ab}k^{ab}]
                           =-1/\ell^2 .
\]
This is the ambient sectional component. The intrinsic Gaussian curvature of a moving slice can vary. For the loop test take shrinking simple disks on a fixed smooth slice, of diameter \(h\), perimeter \(O(h)\) and area at least \(c_0 h^2\), \(c_0>0\). In a smooth frame with connection zero at the base point the connection on the disk is \(O(h)\). Terms beyond the first in the ordered exponential and the logarithm cost \(O(h^4)\), as does the integral of the quadratic connection term. Stokes' theorem then gives minus the base-point curvature on the oriented tangent plane times the area up to \(O(h^3)\), including the variation of the tangent plane. Dividing the signed tangential component by area gives the stated limit.

For a statement within the reduced theory first define
\[
 \mathcal{K}[D]=\frac{\int_D K_\parallel\dd\cA}{\int_D\dd\cA}
\]
on the regular constraint surface. This function is constant in the sector, so its quantization there is \(\widehat{\mathcal{K}}=-\ell^{-2}\one\). For every nonzero success probability,
\[
 \frac{\Tr[P_j^X\widehat{\mathcal{K}}\,\mathcal{D}_\gamma(\rho)]}
      {\Tr[P_j^X\mathcal{D}_\gamma(\rho)]}=-1/\ell^2 .
\]
The same result holds for the unconditioned ensemble, a joint inverse and the calibrated channels under the same regularity condition. On full vacuum solutions \(R_3=-6/\ell^2\), independently of the sign of \(G_N\). A single constraint on one spatial slice alone gives just the sectional component. When no common finite rectangle is available, use the local constraint or shrink the physical ruler at fixed \(p\) before the large-order limit.

This order of operations does not define a composite of a bare Wilson loop and the inverse of a fluctuating area on an unprojected metric integral. Contacts, stressed rods and operator ordering could affect that different observable. The spherical continuation used on one side of the turning point in \eqref{eq:gram} also has its own metric. Its distances cannot be substituted into the Lorentzian ruler of \eqref{eq:fan}.

\subsection{What follows about emergence}
The two states we started with give precisely the same distribution of \(l\). At \(\gamma=p^{-3}\) a single pointer reading can barely distinguish even the two extreme labels. Yet discarding that reading changes an exponentially small overlap probability into a power law. What has the pointer changed?
\begin{enumerate}[label=(\roman*)]
\item The populations of \(l\) are unchanged. The transition tests their relative phases. In the specified cut the whole exponential in \eqref{eq:coh} comes from cancellation of amplitudes whose absolute weights sum to one. Recording, erasing and undoing the phase give separate tests, quantified by the four-term law and the conditional distributions.
\item A collective metric action with a marked closed axis accounts for the ordered transition in \cite[Section 8]{I}. The trace response isolates the Gram determinant from the coherent prefactor, whereas the first rounded reading in \eqref{eq:rel} probes the axis length. Table~\ref{tab:meters} shows how this inference depends on the calibration. Neither the many real orders nor their phase cancellation proves that many inequivalent microscopic spacetime histories dominate every joint representation. The meter comparison limits what can be concluded from an unconditioned channel alone.
\item In the regular constrained sector the local curvature is fixed even when the intermediate conditional cells degenerate. This experiment supplies no evidence for generation or loss of that curvature by coherence. A stronger claim would require a different, independently specified local observable or a change in the local dynamics. No microscopic instanton, real BTZ exterior or global cycle in the unrestricted space of metrics has been established by the measurement analysis.
\end{enumerate}

Three questions remain open. Which parts of the four-term law persist for other positive semidefinite dephasing kernels with unit diagonal? Which families of meters chosen independently of the saddle recover its length response? Finally, can an operator defined before reduction reproduce the area-normalized holonomy after the constraints are imposed?

\clearpage
\appendix
\section{Uniform wave estimates and the sharp record}\label{app:turn}
\subsection{The lower endpoint fixes the normalization}
Set \(w_l=(-1)^l U_{lj}\). Equations \eqref{eq:fixed}--\eqref{eq:jac} give
\begin{equation}\label{eq:row}
 b_{l+1}w_{l+1}+b_l w_{l-1}=(d_l-2\cos a)w_l,\qquad
 w_0=D_j^{-1/2},\qquad \mu_l=w_l^2 .
\end{equation}
Write \(B_0=B(0)=\sin^2 a,\ \delta=k(0),\ v_p=\cos\delta=c/(1-c)\). With the links replaced by \(B_0 m/\sqrt{m^2-1/4}\) and the diagonal on the right by \(2B_0 v_p\), the normalized solution is \(\sqrt{2l+1}\,\mathsf{P}_l(v_p)\), where \(\mathsf{P}_l\) is the Legendre polynomial. This follows from its three-term recurrence. At row \(m\ge1\) the transfer differs by \(O(m^{-2})\) from a constant matrix with separated eigenvalues \(e^{\pm\ii\delta}\). In its eigenbasis the forward and inverse products over every consecutive interval are bounded by a constant times \(\prod_{m\ge1}(1+C/m^2)\), with the finitely many first rows handled separately. The difference of the actual coefficients from this model is \(O(\ee^2(m+1)^2)\), by the exact factor
\[
 b_m=B(m\ee)\left(1-\frac{\sin^2\theta}{\sin^2(m\ee)}\right)^{-1/2}.
\]
Thus variation of the products, including the initial row, gives
\begin{equation}\label{eq:leg}
 w_l/w_0=\sqrt{2l+1}\,\mathsf{P}_l(v_p)+O(\ee^2(l+1)^3),
 \qquad 0\le l\le l_0+1,\quad l_0=\lfloor\ee^{-1/3}\rfloor.
\end{equation}
In particular the normalized components are uniformly bounded.

For clarity the endpoint phase follows directly from
\[
 \mathsf{P}_l(\cos\delta)=\frac1\pi\int_0^\pi
                (\cos\delta+\ii\sin\delta\cos u)^l\dd u .
\]
Sum the geometric series and use the tangent half-angle substitution to obtain the generating function \((1-2z\cos\delta+z^2)^{-1/2}\). The integrand modulus decays exponentially away from the two endpoints. At zero the logarithm of the base is
\(\ii\delta-\ii e^{-\ii\delta}\sin\delta\,u^2/2+O(u^4)\).
Its Gaussian root with positive real part, and the conjugate at the opposite end, give
\[
 \sqrt{2l+1}\,\mathsf{P}_l(\cos\delta)=
 \frac{2}{\sqrt{\pi\sin\delta}}
          \cos((l+1/2)\delta-\pi/4)+O((l+1)^{-1}).
\]
The rescaled quartic error is \(O(l^{-1})\) in the bounded amplitude. The constants are uniform with \(\delta\) in a compact subset of \((0,\pi)\). These normalizations also follow from the classical Legendre identities \cite{DLMF}.

\subsection{Propagation to a turning width}
For \(0<t<t_c\) put \(d=t_c-t,\ H=(1+c)/B-1\), \(A_0=2\sqrt{\sin a/p}\), and
\[
 W^\pm(t)=(B(t)\sin k(t))^{-1/2}e^{\pm\ii Q_0(t)/\ee}.
\]
At \(l_0,l_0+1\) the two coefficients of \(w/A_0\) in these columns are \(e^{\mp\ii\pi/4}/2+O(\ee^{1/3})\). Indeed \(Q_0(t_l)/\ee=(l+1/2)\delta+O(t_l^3/\ee)\), \(2w_0\sqrt{B_0/\pi}=A_0[1+O(\ee^2)]\), and the two phases are separated at this end.

For each column the residual in \eqref{eq:row}, divided by its envelope, is \(O(\ee^2(t^{-2}+d^{-2}))\) down to \(d=R\ee^{2/3}\) with \(R\) large and fixed. Use midpoint links \(B(t\pm\ee/2)[1+O(\ee^2/t^2)]\). The zeroth order equation is \(2B\cos k=2(1-B)-2\cos a\). At first order the logarithmic envelope derivative is \(-B'/(2B)-k'\cot k/2\), canceling the phase and link terms. The envelope second derivative divided by itself is \(O(1+d^{-2})\), \(k'=O(d^{-1/2})\), and \(k''=O(d^{-3/2})\). Taylor's formula on both cells now gives the stated residual.

The two-row determinant has magnitude twice the product of the envelopes times the sine of the phase difference. The sine has lower bound \(C\sqrt d\) near the turn and is separated from zero elsewhere on this range. Thus the coefficient transfer differs from the identity by \(O(\ee^2(t^{-2}+d^{-5/2}))\). Summing to a variable stopping point gives \(O(1/l_0+\ee d^{-3/2})\), bounded by \(O(\ee^{1/3}+R^{-3/2})\). More explicitly, let \(M_l\) have the two wave columns evaluated in rows \(l,l-1\) and let \(T_l\) be the exact transfer to rows \(l+1,l\). Only the first row of \(T_l M_l-M_{l+1}\) is nonzero. Applying \(M_{l+1}^{-1}\) costs the reciprocal envelope and at most \(C/\sqrt d\) near the turn. Hence for \(E_l=M_{l+1}^{-1}T_lM_l-1\), the product error is bounded by \(\exp(\sum_l\|E_l\|)-1\). The sum is bounded and has the stated order, so the product obeys the same estimate. We obtain
\begin{equation}\label{eq:wave}
 w_l=\frac{2\sqrt{\sin a/p}}{\sqrt{B(t_l)\sin k(t_l)}}
 \left\{\cos\left(\frac{Q_0(t_l)}{\ee}-\frac\pi4\right)
                +O(\ee^{1/3}+\ee d^{-3/2})\right\},
 \quad l\ge l_0,\ \ d=t_c-t_l\ge R\ee^{2/3}.
\end{equation}
The error is additive inside braces. In particular both components of each adjacent pair use the same bounded coefficients. Subtracting those two rows, with their phase increment \(O(\sqrt d)\) and relative envelope change \(O(\ee/d)\), gives
\begin{equation}\label{eq:diff}
 |w_l|\le C\sqrt\ee\,d^{-1/4},\qquad
 |w_{l+1}-w_l|\le C\sqrt\ee\,d^{-1/4}(\sqrt d+\ee/d).
\end{equation}
This difference estimate uses the two-component representation. Subtracting independent scalar remainder bounds in \eqref{eq:wave} would lose the needed power close to the turn.

\subsection{A bounded Airy region and the upper tail}
Let \(\beta^3=2H'(t_c)>0,\ z=\beta(t-t_c)/\ee^{2/3}\), with mesh \(\eta=\beta\ee^{1/3}\). For \(f_l=\ee^{-1/3}w_l\) use the vector \((f_l,(f_l-f_{l-1})/\eta)\). Since \(2(H-1)=\beta^3(t-t_c)+O((t-t_c)^2)\) and the link difference is \(O(\ee)\), its transfer on a fixed bounded \(z\)-interval is
\[
 1+\eta\begin{pmatrix}0&1\\z&0\end{pmatrix}+O_R(\eta^2).
\]
The two components are bounded at the left matching point by \eqref{eq:diff}. Over \(O_R(\eta^{-1})\) steps the product stays bounded. Thus throughout \(|t-t_c|\le R\ee^{2/3}\),
\[
 w_l=O_R(\ee^{1/3}),\qquad w_{l+1}-w_l=O_R(\ee^{2/3}).
\]
Only bounds on this region are required, so no Airy connection coefficient is an input.

On its right the diagonal on the right of \eqref{eq:row} exceeds the sum of the links. The upper boundary \(b_{N+1}=0\) fixes positive ratios \(r_l=w_l/w_{l-1}\le1\) by backwards substitution. For a quantitative bound write \(z'=t_l-t_c\) and \(r_*(t)=\exp[-\arcosh H(t)]\). On a fixed interval short of \(T\), substituting \(r_*(t_l+\ee)\) into
\[
 r_l=b_l/(d_l-2\cos a-b_{l+1}r_{l+1})
\]
gives \(r_*(t_l)+O(\ee/\sqrt{z'})\). The exact divided difference of the ratio map is \(b_{l+1}/b_l\) times the product of the two outputs. With one input the trial root this is at most \(1-c_0\sqrt{z'}\) near the turn. Iterate from a fixed distance farther into the strict tail. Indeed at a starting distance \(z'\) the later forcing errors are at most \(C\ee/\sqrt{z'}\), and the subsequent contraction products sum to at most \(C/\sqrt{z'}\). The unknown bounded terminal error crosses a fixed length with strict contraction. It follows that \(r_l=r_*(t_l)+O(\ee/z')\) in the near part. At \(z'\ge R\ee^{2/3}\), increasing the fixed \(R\) if needed, \(r_l\le1-c_3\sqrt{z'}\) there. Beyond this part monotonicity suffices. Thus
\[
 |w_l|\le C_R\ee^{1/3} e^{-c_4(t_l-t_c)^{3/2}/\ee}
\]
up to a fixed distance on the right, with exponential suppression farther out. The transition region and upper tail contribute \(O_R(\ee)\) to \(\sum w_l^4\). The low cells through \(l_0\) contribute \(O(\ee^{5/3})\) by \eqref{eq:leg}.

\subsection{Fourth powers, logarithmic layers and a chord moment}
Near the turn,
\[
 B(t)^2\sin^2k(t)=\sin^2 a\left(1-\frac{2c^2}{(1-c)\cos^2(t/2)}\right)
                 =\sin^2 a\tan(t_c/2)d+O(d^2).
\]
Away from a fixed small turning neighborhood the fourth powers sum to \(O(\ee)\). In that neighborhood \eqref{eq:wave} gives the expansion
\[
 \sum_l w_l^4=
 \frac{4\ee^2}{\pi^2}\cot(t_c/2)
 \sum_{R\ee^{2/3}\le d\le d_0}
           \frac{\cos^4(Q_0(t_l)/\ee-\pi/4)}{d}
             +O_R(\ee).
\]
Indeed the error integral against \(\dd d/d\) is bounded by \(C(1+\ee^{1/3} L_p+R^{-3/2})\), using the bounded error in braces.

On a dyadic interval \(h\le d\le2h\), both nonconstant harmonics of \(\cos^4\) have monotone increments between \(C\sqrt h\) and \(\pi\) after decreasing \(d_0\). Their partial sums are \(O(h^{-1/2})\). To see this divide consecutive differences of the exponential by the phase ratio minus one. The total variation of the reciprocal is \(O(h^{-1/2})\) by monotonicity along the unit circle. Another partial summation for \(1/d\) gives \(O(h^{-3/2})\). Summation over dyadic intervals costs \(O_R(\ee^{-1})\) before multiplication by \(\ee^2\). The constant harmonic \(3/8\) sees the logarithmic interval of length \((2/3)L_p+O_R(1)\). Since \(4(3/8)(2/3)=1\), this proves \eqref{eq:sharp}. Restricting the sum to \(\ee^b\le d\le\ee^{a'}\) for \(0<a'<b<2/3\) gives limiting probability \(3(b-a')/2\). These intervals exhaust the limiting mass, proving \eqref{eq:layers} including the claim on the sign of \(d\).

For the chord moment set \(c_l'=\mu_lH_l\) and extend by zero. Parseval for \(e^{-\ii s/2}G_p\) gives the equality in \eqref{eq:chord}. The ratio \(H_{l+1}/H_l=e^{\ii(\pi+t_l+\theta)}\) differs from \(e^{-\ii s_*}\) by \(O(d+\ee)\) in the left turning neighborhood. By \eqref{eq:diff},
\[
 |\mu_{l+1}-\mu_l|\le C\ee(1+\ee d^{-3/2})=O_R(\ee)
                 \quad(d\ge R\ee^{2/3})
\]
there. The squared differences sum to \(O_R(\ee)\), and the additional phase errors cost at most \(C\sum_l\ee^2(d+\ee)^2/d=O(\ee)\) on this band. On its complement use the fourth-power bounds and the two endpoint terms. This proves Lemma \ref{lem:turn}.

\section{The endpoint response before first contact}\label{app:low}
\subsection{Finite contour for an even test}
We record precisely the contour input from \cite[Section 7 and Appendix F]{I}. Let \(X(t)=2\cos t\) as a scalar argument, \(R_j(X)=\det(X-Y_{[j+1,N]})/\prod_{i=j+1}^N b_i\) and
\begin{align*}
 S_p(t)&=\prod_{r=N+2}^{p-N-1}\sin[(t+(r-1/2)\ee)/2],\\
 m_p(t)&=\frac{\sin t}{\sin\theta}\frac{D_N}{D_j^2}
             \left(\frac{S_p(t)}{S_p(\theta)}\right)^2 R_j(X(t))^2,\qquad
 W_p(t)=\frac{\ii m_p(t)e^{-2\ii Q_0(t)/\ee}}
                      {\ee(1+e^{-2\pi\ii t/\ee})}.
\end{align*}
The upper-wall solution gives \(m_p(t_l)=\mu_l\), with odd reflection and zeros at the unused sites. For even entire \(f\) the exact residue identity is
\begin{equation}\label{eq:contour}
 \begin{aligned}
 e^{\ii\ee/8}\sum_l\mu_l H_l f(t_l)=\int_\Gamma
  \big\{& f(t) W_p(t)e^{\ii\phi(t)/\ee}\dd t\\
  &+f(\bar t)\overline{W_p(t)}
      e^{\ii(\bar t^2-\overline{\phi(t)})/\ee}\dd\bar t\big\}.
 \end{aligned}
\end{equation}
Indeed surround \([-T,T]\) by a lower arc and its central inversion and use the poles of
\(\ii m_p(t)e^{\ii t^2/(2\ee)}f(t)/(2\ee\cos(\pi t/\ee))\).
The lower arc is the reversed reflection \(t\mapsto-\bar t\) of \(\Gamma\) followed by \(\Gamma\), which goes from \(-\ii Y\) to \(T\) through the lower strip, approaching \(T\) vertically. Oddness of \(m_p\) and evenness of the remaining factors account for the two equal halves before reflection. This also explains why the reflected multiplier is \(f(\bar t)\), even if \(f\) does not take real values.

On a compact interior path or a fixed compact segment of the negative imaginary axis off zero, \(W_p=\sin a/(2\pi B\sin k)[1+O(\ee)]\). On the short final vertical \(\ee\log|m_p(t)|\le-2\Im Q_0(t)+o(1)\) uniformly. These are resolvent estimates of \cite[Appendix F]{I}, prior to the evaluation of the exchange integral. Thus for \(t=x-\ii y\) the two losses in units of \(1/\ee\) are
\[
 \mathcal{L}(x,y)=\Im\phi(x-\ii y),\qquad \mathcal{L}(x,y)+2xy ,
\]
up to subexponential factors. In particular we can estimate even probes without presupposing anything about the odd response.

\subsection{Why the even part is exponentially small}
Let \(|s|\le s_0<\lim s_f\). In \eqref{eq:contour} take \(f(t)=\cos(st/\ee)\), which costs at most \(e^{s_0 y/\ee}\). Up to a phase, the left-hand side is the even part of \(G_p(s)\). On \(0\le x\le t_c\), \(\mathcal{L}(x,0)=0\) and
\[
 \partial_y\mathcal{L}(x,0)=\pi-x-2k(x)\ge s_f .
\]
The lower-side continuation of \(k\) is continuous at \(t_c\). On a slightly larger interval ending to the right of \(t_c\), the derivative for sufficiently small positive \(y\) is therefore bounded below by \(s_0+\delta_1\) for a fixed \(\delta_1>0\). On the remaining real rim through \(T\) the loss has a strictly positive minimum because \(k=\ii\arcosh((1+c)/B-1)\) beyond \(t_c\). The terminal logarithm is integrable, and \(\partial_y\mathcal{L}=\pi-x-2\Re k\) is bounded there from the interior. Take a small fixed height \(y_1\) and run \(\Gamma\) horizontally at depth \(y_1\), then vertically to \(T\). Both losses minus \(s_0 y\) have a strict positive gap. The short last vertical uses the stated logarithmic bound and \(T/\ee=N+1\in\mathbb Z\). In particular \(1+e^{-2\pi\ii t/\ee}=1+e^{-2\pi y/\ee}\ge1\) on \(t=T-\ii y\). Polynomial factors from any fixed number of derivatives in \(s\) are absorbed. This proves
\begin{equation}\label{eq:even}
 \sup_{|s|\le s_0}\left|\partial_s^k\{G_p(s)+G_p(-s)\}\right|
                         \le C_k e^{-\kappa/\ee}
\end{equation}
for some \(\kappa>0\). This use of a low horizontal contour needs neither a saddle continuation in \(s\) nor a uniform asymptotic on a real oscillating rim.

\subsection{Positive-frequency extraction}
Work on the circle of length \(4\pi\), with frequencies \(r/2\) for integral \(r\). Take a smooth even cutoff \(\chi\) equal to one on \([-1,1]\) and zero outside \([-2,2]\), and \(L=p^\alpha\) for a small fixed \(\alpha>0\). On the half-sum \((G_p(s)+G_p(-s))/2\) controlled by \eqref{eq:even} apply the multiplier \(2(1-\chi(r/L))\) for positive \(r\), zero for nonpositive \(r\), times a smooth upper cutoff equal to one through all occupied frequencies and zero beyond \(C p\). This recovers exactly the part of \(G_p\) complementary to \(\chi((2l+1)/L)\).

The kernel has supremum \(O(p)\). At fixed positive distance from zero its \(k\)-th derivative is bounded by \(C_{m,k}(L^{k+1-m}+p^{k+1-m})\) for \(m>k+1\). Multiply by \((1-e^{\ii s/2})^m\) and sum the \(m\)-th finite differences of the smooth multipliers times \(r^k\). In the middle, where they are constant before multiplication, this difference vanishes. On the two transitions the sum is bounded by their widths times the indicated powers. Convolve using \eqref{eq:even} on a slightly larger interval than the compact interval of interest and \(|G_p|\le1\) on its complement. The recovered high modes and their fixed derivatives are smaller than every power of \(p^{-1}\) there.

\subsection{Evaluation of the smooth endpoint sum}
For \(l\le 2L\) and \(\alpha<1/(k+4)\), \eqref{eq:leg} gives
\[
 D_j\mu_l=(2l+1)\mathsf{P}_l(v)^2+O((L+1)/p+(L+1)^3/p^2),
 \qquad H_l=(-1)^l[1+O((L+1)^2/p)] .
\]
Replacing \(v_p\) by \(v\) costs \(O(1/p)\) per step in the bounded transfer products. The summed errors through \(k\) derivatives are \(O_k((L+1)^{k+3}/p)=o(1)\). For the quantitative bound in Section \ref{sec:law} use \(\alpha=1/10\). The error for \(0\le k\le2\) is \(O(p^{-1/2})\). The high-mode projection error and the smooth truncation error on a regular arc can be made \(O(p^{-1})\) by taking enough differences. The bounds hold on the compact interval, including zero. We now evaluate the smooth truncation of the series
\[
 \sum_{l\ge0}(-1)^l(2l+1)\mathsf{P}_l(v)^2 e^{\ii(2l+1)s/2}.
\]
For two unit vectors of height \(v\) the mean of \(\mathsf{P}_l\) of their scalar product over the relative azimuth is \(\mathsf{P}_l(v)^2\). Indeed let the second height vary. The average solves the Legendre equation of eigenvalue \(-l(l+1)\) in that height, is polynomial, and is fixed at height one. This also follows from the addition theorem \cite{DLMF}. With \(u(\psi)\) from \eqref{eq:constants}, the generating function and its derivative give, for \(|z|<1\),
\[
 \sum_{l\ge0}(-1)^l(2l+1)\mathsf{P}_l(v)^2 z^{2l+1}
   =z(1-z^4)\int_0^{2\pi}\frac{\dd\psi}{2\pi}
                         (1+2u(\psi)z^2+z^4)^{-3/2}.
\]
On \(z=e^{\ii s/2}\), \(\cos s+u(\psi)>0\) for \(|s|<\pi-2\arccos v\). This contains the interval of the lemma since \(\sigma'(0)=-1\) and \(\sigma(0)\to\pi-2\arccos v\).

The radial boundary value is a periodic distribution by polynomial growth of its coefficients. The smooth truncation converges with all the required derivatives on each smaller regular arc. Split that distribution by a smooth cutoff supported on the larger arc. The regular part has rapidly decreasing Fourier coefficients, and convolution of the other part with the smooth truncation kernel is smaller than every power of \(1/L\) by the same finite differences as above. Thus we have not summed a divergent pointwise series. Substitution of \(z=e^{\ii s/2}\) with the root fixed from \(s=0\) gives exactly \eqref{eq:low}, proving Lemma \ref{lem:low}.

\section{Localization of the first stationary band}\label{app:band}
We prove Lemma \ref{lem:first}. Unlike the even estimate in Appendix \ref{app:low}, this argument keeps the phases of the positive-frequency coefficients. All constants are uniform on the two small fixed bands.

\subsection{Excising the turn in a norm that sees the phase}
Let \(a_l=\mu_lH_l\) on \(t_l\ge t_c-\ee^{1/3}\), zero elsewhere. We claim
\begin{equation}\label{eq:exc}
 \sum_l |a_{l+1}-e^{-\ii s_*}a_l|^2=O(\ee^{4/3}).
\end{equation}
In the excised allowed interval down to \(d=R\ee^{2/3}\), \eqref{eq:diff} gives \(|\mu_{l+1}-\mu_l|\le C_R\ee\) on \(O(\ee^{-2/3})\) sites. The same bound holds over the fixed Airy region by its paired value and difference estimates. On the right tail monotonicity gives total variation \(O_R(\ee^{2/3})\), hence sum of squares \(O_R(\ee^{4/3})\). For the phase part, on \(|t_l-t_c|\le\ee^{1/3}+2\ee\) the squared ratio error is \(O(\ee^{2/3})\) times \(\mu_l^2\), summing to \(O(\ee^{5/3}L_p)\) by \eqref{eq:sharp}. The farther right tail is smaller than every power by the ratio bound of Appendix \ref{app:turn}. At the artificial entry edge the squared jump is \(O(\ee^{5/3})\) by \eqref{eq:diff}. This proves \eqref{eq:exc}. Both bands are separated from \(s_*\), so Parseval as in \eqref{eq:chord} bounds their squared norm from the excised part by \(O(\ee^{4/3})\).

At the low end, through \(l_0\), the squared norm cost is \(O(\ee^{5/3})\) by \eqref{eq:leg}. In the middle \(\ee d^{-3/2}=O(\ee^{1/2})\). Replacing \(\mu_l\) by the square of the leading wave costs \(O(\ee^{5/3}L_p)\) in squared norm, using the additive envelope error \(O(\ee^{1/3})\) in \eqref{eq:wave} and \(\sum\ee^2/d=O(\ee L_p)\). The size of the omitted coefficients alone near the turn would be too large. The first-difference estimate is what permits the excision. For example, with \(w_l^{(0)}\) denoting the displayed cosine term including its envelope, we used
\[
 \left|w_l^2-(w_l^{(0)})^2\right|^2
 \le \left|w_l-w_l^{(0)}\right|^2
      \left(|w_l|+|w_l^{(0)}|\right)^2
 \le C\ee^{2/3}\frac{\ee^2}{d}.
\]
This bound remains valid at an exact node.

\subsection{The phase and the factor of two}
At a half step
\[
 H_l=\ii e^{-\ii\ee/8}\exp\!\left[\frac{\ii}{\ee}(t_l^2/2-\pi t_l)\right].
\]
In the square of the cosine in \eqref{eq:wave}, the constant term is \(1/2\). The terms \(e^{\pm2\ii Q/\ee}\) have coefficients \(\mp\ii/4\), respectively. Thus the positive harmonic has coefficient
\[
 \frac{4\sin a}{p B\sin k}\,\frac{\ii(-\ii)}4
                    =\ee\frac{\sin a}{2\pi B\sin k}.
\]
It is a full positive-frequency contribution. Taking the even projection here would divide it by two.

Stationarity modulo \(2\pi\) for the three harmonic phases with slip \(s\) requires one of
\[
 s=\pi-t,\qquad s=\pi-t-2k(t),\qquad s=\pi-t+2k(t)
                          \pmod{2\pi}.
\]
The first has positive minimum \(s_*\). The third decreases from \(\pi+2k(0)\) to \(s_*\). Its negative alias has magnitude at least \(\pi-2k(0)>s_f\). The middle one has the unique minimum \(s_f\), below both endpoint values. Choose the bands narrower than these strict separations. Only the positive band can see a stationary point, and there it occurs in the positive harmonic on the support where \(\chi_f=1\).

Off this support the nonstationary increments are uniformly separated from \(2\pi\mathbb Z\) on finitely many monotone pieces. Indeed the smooth phase derivative is monotone on each side of the single minimum, or monotone on the whole interval for the other two. The discrete increments are its cell averages. At most a bounded number of cells straddle a monotonicity boundary. The weights have maximum and total variation \(O(\ee^{5/6})\), since \(B^2\sin^2 k\) decreases to zero linearly at \(t_c\) and we stopped at \(d=\ee^{1/3}\). Smooth cutoff derivatives have bounded cost. Summing by parts therefore gives \(O(\ee^{5/6})\) pointwise on each nonstationary piece, and \(O(\ee^{5/3})\) in squared norm. The surviving sum is exactly \(G_\mathrm{loc}\). Together with \eqref{eq:exc} this proves \eqref{eq:band}.

\section{Calibration on the product contour}\label{app:cal}
\subsection{Real and complex bounds}
Write \(t_0=x_0-\ii y_0\) as in \eqref{eq:saddle}, with \(0<x_0<\pi/2,\ y_0>0\). Since \(\cos x_0\cosh y_0=c^2<1/4\), one has \(x_0>6/5\) using \(\cos(6/5)\ge1-(6/5)^2/2>1/4\). Also \(\sin x_0>\sqrt{15}/4\) and \(\Delta<3\sqrt3/4\), so \(\sinh y_0<3/\sqrt5<\sinh(6/5)\). Hence \(x_0>y_0>0\) uniformly near the limiting data. In particular \(\xi=\Re(t_0^2)>0,\ \eta=-\Im(t_0^2)>0\) stay separated from zero.

For the first rounded scale \eqref{eq:g1}, the real bound follows by putting \(r=\sqrt n\,t\) and bounding \(r\,\operatorname{erfc}(r)\) on \(r\ge0\). In fixed neighborhoods of the two centers, \(\Re(t^2)>c_3>0\) and \(\Re t>0\). The horizontal integral for the error function tail gives
\begin{equation}\label{eq:round}
 g_n(t)=t+O(e^{-c_4 n})
\end{equation}
there. Indeed the modulus along the ray \(t+h\), \(h\ge0\), is bounded by \(e^{-n(c_3+2h\Re t+h^2)}\) before the prefactor. On every fixed compact complex set the straight integral instead gives \(|g_n|\le C_0^n\) after increasing \(C_0\).

The denominator in \eqref{eq:g2} is at least \(C4^{-n}/\sqrt n\). On \([3/4,1]\) one has \(r(1-r)\le3/16\). This gives the real tail and derivative estimates used in Section \ref{sec:calib}. On a fixed compact complex set the numerator is bounded by a constant raised to \(n\) by integration along a straight segment. Since \(R(t^2)\) vanishes at \(t_0,\bar t_0\), extracting \(R(t^2)^{n+1}\) in that integral gives, with one fixed larger \(C_0\),
\begin{equation}\label{eq:adaptbound}
 |\widetilde g_n(t)-g_n(\sqrt\xi)|\le C_0^n |t-t_\mathrm{center}|^{n+1}
\end{equation}
near either center. The global bound \(|\widetilde g_n|\le C_0^n\) holds on all the finite paths used next. The estimates use two separately bounded analytic continuations. Closeness of the real scales by itself would give no such continuation estimate.

\subsection{The contour gaps after inserting the meter}
Use \eqref{eq:contour} and its conjugate on independent variables \(t,z\). The multiplier \(M_f(t,z)=\exp[-u(f(t)-f(z))^2]\) is even in each for the two rounded scales. Thus the residue identity applies exactly, with the reflected terms included. Use the finite descent of \cite[Section 7]{I}. On its primary path the sole leading neighborhood has center \(t_0\), loss \(2V(a)\), and horizontal increasing tangent with \(\Re[-\ii\phi''(t_0)]>0\). There is a uniform strict excess outside any fixed center neighborhood, including the real endpoint. The reflected term has a strict excess everywhere. The conjugate integral has the conjugate primary center and the same estimates. These are the only global saddle inputs to this comparison.

On the product of all the paths the logarithm of the modulus of the multiplier is bounded above by \(4|u| C_0^{2n}\). Choose \(2d_0\log C_0<1\). Then this bound is \(o(1/\ee)\) uniformly for \(|u|\le L_p^\alpha\). All fixed exterior gaps survive. Shrink the two fixed central neighborhoods so that \eqref{eq:round} and \eqref{eq:adaptbound} give bounded calibrations. There the real quadratic loss bounds give
\[
 \int_\mathrm{centers}|\text{unweighted product density}|
     \le C\ee\,e^{-4V(a)/\ee}\le C'\pzero
\]
by \eqref{eq:coh}. Off the central square of radii \(\ee^{1/4}\) inside these neighborhoods the Gaussian loss relative to this bound is at least \(c_5/\sqrt\ee\) in the exponent, against only \(O(|u|)\) from the multiplier.

On the square \eqref{eq:round} gives
\[
 M_{g_n}(t,z)=e^{u\Lambda_0^2}
            \big[1+O(|u|(\ee^{1/4}+e^{-c_4 n}))\big].
\]
The sign comes from \((t_0-\bar t_0)^2=-\Lambda_0^2\). For the other scale,
\(C_0^n(\ee^{1/4})^{n+1}\le e^{-c_6L_p^2}\) for large \(p\), so \eqref{eq:adaptbound} gives \(M_{\widetilde g_n}=1+O(|u| e^{-c_7 L_p^2})\). Subtract the constant multiplier times the exact unweighted product integral before estimating the remainder in absolute value. This retains its entire prefactor. It proves \eqref{eq:rel}, including the stronger first error \(o(\ee)\) at \(u=\ee\). The same proof on a fixed complex disk in \(u\) gives derivative comparisons by Cauchy's formula.

\subsection{Relative tolerance after an attempted inverse}
The endpoint estimate and its error in Section \ref{sec:proof} also apply to any residual translation in \eqref{eq:rem}. In particular, if \(\sum_i b_i^2/(2\gamma_\mathrm{coh})\to z<\infty\), then the relative error of the recovered probability tends to \(z\). For a prescribed limiting fractional tolerance \(\delta>0\) this requires \(\limsup\sum_i b_i^2/(2\gamma_\mathrm{coh})\le\delta\) in the weak residual regime. To see necessity if this ratio is unbounded take a subsequence along which the ratio diverges and use the lower bound from the positive sum in \eqref{eq:four}. For a bounded ratio pass to converging subsequences. The independent register overlaps multiply, so their contributions to the residual strength add.

\ifdim\pagetotal>.55\textheight\clearpage\fi
\section*{Acknowledgment}
A generative AI tool (AI) assisted with drafting and checking the analytic presentation.

\end{document}